\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Gaussian primes on almost all lines at the cube root scale},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\wh}{\widehat}

\newcommand{\ind}{\mathbf 1}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\ov}{\overline}

\newcommand{\cR}{\mathcal R}

\newcommand{\cW}{\mathcal W}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\newcommand{\cL}{\mathcal L}

\newcommand{\cP}{\mathcal P}

\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}

\newcommand{\cF}{\mathcal F}
\newcommand{\cI}{\mathcal I}

\newcommand{\OO}{\mathcal O}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathrm N}
\newcommand{\ei}{\mathrm e}
\newcommand{\ang}[1]{\chi_{#1}}
\newcommand{\llg}{\mathrel{\ll_{\log}}}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}

\newcommand{\Lamb}{\Lambda_i}
\newcommand{\mub}{\mu_i}

\newcommand{\frS}{\mathfrak S}
\newcommand{\afr}{\mathfrak a}
\newcommand{\pfr}{\mathfrak p}
\newcommand{\bfr}{\mathfrak b}
\newcommand{\clog}{\operatorname{Log}}

\begin{document}
\begin{center}
{\Large\bfseries Gaussian primes on almost all lines\\[3pt]
at the cube root scale\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $N\le n\le2N$ and $1\le m\le H\le N$. For
$H\ge N^{1/3-o(1)}$ we obtain the predicted asymptotic
for primes of the form $n^2+m^2$ for almost all $m$.
At $H=N^{1/3}$ the mean absolute error in the von Mangoldt sum,
maximized over intervals separately on each line, is
$O(N(\log\log N)^2/(\log N)^2)$. For the Liouville and
M\"obius functions the corresponding bound is
$O(N(\log\log N)^3/(\log N)^3)$. For the sum of the signs
over the whole rectangle we obtain cancellation down to
$H\ge N^{2/9+\eps}$.

We bound a fourth moment of smooth Hecke polynomials in a
rectangle of angular and radial frequencies. An angular expansion
of the determinant of two Gaussian fractions leads to a spectral
large sieve for a convolution. A second application of Poisson
summation detects the determinant of a complex quadratic form.
At the cube root we estimate two contributions from products
of primes both on the lines and in their periodic approximation.
A smooth cutoff after division by small factors gives a
M\"obius difference at each prime dividing those factors.
\end{abstract}
\tableofcontents
\section{How far from the real axis?}\label{sec:results}

Suppose that one looks for Gaussian primes $n+im$ with
$N<n\le2N$ on the first $H$ horizontal lines above the
real axis. Even if the total count in this rectangle is
known, it could be unevenly distributed among lines with
the same predicted density. How small can $H$ be if we want
an asymptotic formula on almost every line separately?

Take $H=\lfloor N^{1/3}\rfloor$, for example. For every
fixed $A>0$, outside $O_A(H(\log N)^{-A})$ values of $m$
in $[1,H]$, our results give simultaneously
\begin{align*}
 \#\{N<n\le2N:n^2+m^2\ {\rm prime}\}
      &=\frS(m)\frac N{2\log N}
                 \left(1+O_A\left(\frac{\log\log N}{\log N}\right)\right),\\
 \#\{N<n\le2N:\Omega(n^2+m^2)\ {\rm even}\}
      &=\frac N2+O_A\left(N\frac{(\log\log N)^2}{(\log N)^2}\right).
\end{align*}
Here $\Omega$ counts prime factors with multiplicity.
The statement leaves open both questions on the first line
$m=1$. The difference between the two errors comes from a
small cofactor in the factorization used to study the signs.

\subsect{Line estimates}
Let $N$ be large, $1\le H\le N$, $X=N^2$, $L=\log X$,
$\ell=\log L$, and $\chi=\chi_{-4}$ the primitive character
modulo four. Use the normalization
\begin{equation}\label{eq:series}
 \frS(m)=\frac4\pi
  \prod_p\frac{1-(1+\chi(p))/p}{(1-1/p)(1-\chi(p)/p)}
       \prod_{p\mid m}\left(1+\frac{\chi(p)}{p-1-\chi(p)}\right).
\end{equation}
The first product is absolutely convergent. For an odd prime
$p$, imposing $p\mid m$ replaces the $1+\chi(p)$ forbidden
classes of $n$ by one. Thus $\frS(5)/\frS(1)=4/3$, whereas
$\frS(3)/\frS(1)=2/3$. By Mertens' estimate
$1/L\ll\frS(m)\ll L$. Its mean is $4/\pi$, by expanding
the second product over squarefree divisors and using
absolute convergence after averaging.

Let $E_m$ and $B_m$ be the suprema over real intervals
$I\subset[N,2N]$ of the following errors, respectively,
\[
   \left|\sum_{n\in I}\Lambda(n^2+m^2)-|I|\frS(m)\right|,
        \qquad
   \left|\sum_{n\in I}P(n,m) f(n^2+m^2)\right|.
\]
We use the von Mangoldt function $\Lambda$, and either the
Liouville function $f=\lambda=(-1)^\Omega$ or the M\"obius
function $f=\mu$, with $P(n,m)=1$ or $\ind_{(n,m)=1}$.
The intervals can be chosen independently on every line.
Write $x_+=\max(x,0)$ and $\log^+ x=(\log x)_+$.

\begin{thm}\label{th:lines}
For $d=\log^+(N/H^3)$ put
$\rho=(\ell+d)/L$ and $\Xi=\ell^2/\log\ell$. Then
\begin{equation}\label{eq:lineav}
  \frac1{NH}\sum_{m\le H} E_m\ll \rho^2,\qquad
  \frac1{NH}\sum_{m\le H} B_m\ll \rho^3.
\end{equation}
For each $A>0$ there is $C_A>0$ such that
\begin{equation}\label{eq:excess}
 \sum_{m\le H}\left((E_m-C_A N\rho\,\frS(m))_+
             +(B_m-C_A N\rho^2)_+\right)\ll_A NH L^{-A}.
\end{equation}
For $H^3/N\ge\exp(C_A\Xi)$, increasing $C_A$ if needed,
\begin{equation}\label{eq:linelog}
                     \sum_{m\le H}(E_m+B_m)\ll_A NH L^{-A}.
\end{equation}
All assertions also hold with $\Lambda$ replaced by
$\ind_{\rm prime}(n)\log n$ as a function of its argument.
\end{thm}

In particular the normalized mean errors for
$H\ge N^{1/3}L^{-D}$ with fixed $D>0$ are respectively
$O_D(\ell^2/L^2)$ and $O_D(\ell^3/L^3)$. For the exceptional
set assertion in the example, use \eqref{eq:excess} with
accuracy $A+4$ and $\log(n^2+m^2)=2\log N+O(1)$.
More generally $d=o(L)$ suffices for relative error $o(1)$
in the prime count on almost all lines and for cancellation
of the signs there. For $H=N^{1/3-\eta}$ with a fixed
small $\eta>0$, \eqref{eq:lineav} instead gives upper limits
$O(\eta^2)$ and $O(\eta^3)$ for the normalized means.

One can use a single exceptional set at all the indicated lengths.
For comparison see \cite[Corollary 1.3]{Lines}.

\begin{cor}\label{cor:common}
There is a set $\cE_0$ of positive integers with
$\sum_{m\in\cE_0}1/m<\infty$ such that for every
$m\notin\cE_0$ and all $N\ge m$ we have, simultaneously
for the weights of Theorem~\ref{th:lines},
\[
 E_m\ll N\frS(m)\rho_m,\qquad B_m\ll N\rho_m^2,\qquad
              \rho_m=\frac{\ell+\log^+(N/m^3)}{L}.
\]
\end{cor}

Thus the prime asymptotic and the sign cancellation on
$[N,2N]$ hold along every sequence with $m\to\infty$,
$m\notin\cE_0$ and $m\le N\le m^{3+o(1)}$. Keeping $m$
fixed while $N$ tends to infinity would leave $\rho_m$
bounded away from zero.

\subsect{Sectors}
Write $\OO=\Z[i]$ and $\N z=z\ov z$ for the norm, also
denoted $\N(z)$ on the principal ideal $(z)$. In the
following statements $X$ is a large norm parameter,
$L=\log X$, $\ell=\log L$, $\Xi=\ell^2/\log\ell$, and we use
\[
  \cR=\{z:X<\N z\le X+Y,\ \arg z\in I\},\quad
  V=Y|I|,\quad Q_0=\max(1/|I|,X/Y)
\]
for $0<Y\le X$ and an arc of length $0<|I|\le\pi/2$
in radians. We count associates separately, uniformly in
the position of the arc.

\begin{thm}\label{th:sector}
Fix $\delta,A>0$. If
\[
    Q_0\le X^{1/3-\delta},\qquad
     V\ge X^\delta\max(X^{5/8},X^{7/12}Q_0^{1/6}),
\]
then
\[
 \sum_{z\in\cR\cap\OO}\Lambda(\N z)=\frac{2V}{\pi}
                                      +O_{A,\delta}(VL^{-A}).
\]
With summand $P(\Re z,\Im z) f(\N z)$ the main term is zero.
For primes, under the single condition $V\ge X^{23/36+\delta}$,
the error in the formula with main term $2V/\pi$ is
\begin{equation}\label{eq:sectend}
          \ll_\delta V
           \left(\frac{\ell+\log^+(Q_0^3/X)}L\right)^2 .
\end{equation}
It is $O_{\delta,A}(V L^{-A})$ if also
$Q_0^3\le X\exp(-C_{\delta,A}\Xi)$ with sufficiently
large $C_{\delta,A}$. The prime statements again allow
the log prime weight.
\end{thm}

For instance, an angular width $X^{-1/4}$ and a norm
interval of length $X^{7/8+\delta}$ meet the first set
of conditions for small $\delta>0$. With $Y=X$ the second
assertion gives an asymptotic at angular width $X^{-1/3}$,
and also for widths $X^{-1/3-o(1)}$.

\begin{thm}\label{th:thin}
For each fixed $\delta>0$, whenever $V\ge X^{11/18+\delta}$,
\[
   \sum_{z\in\cR\cap\OO}P(\Re z,\Im z) f(\N z)
                                  \ll_\delta V\ell/L .
\]
For $N^{2/9+\delta}\le H\le N$ we also have
\[
        \sum_{m\le H}\sum_{N<n\le2N} P(n,m)f(n^2+m^2)
                   \ll_\delta NH \frac{\log\log N}{\log N}.
\]
\end{thm}

The last sum permits cancellation between different lines.
Its smaller threshold does not yield \eqref{eq:lineav}
for those values of $H$. Throughout the paper sums over
$m\le H$ start at one. Implicit constants may depend on
fixed support, derivative and divisor bounds, and on fixed
margins and logarithmic accuracy parameters. Estimates with
varying finite characters can have ineffective constants
owing to the use of Siegel's theorem.

\section{Where two thresholds meet}\label{sec:guide}

\subsect{Earlier work}
Fouvry and Iwaniec \cite[Theorem 1]{FoI} allow arbitrary
bounded weights in one coordinate in their theorem on
Gaussian primes. Their error has the scale $X(\log X)^{-A}$
at norm $X$. Our strip has area $NH$ with $X=N^2$.
The distinction is substantial at $H=N^{1/3}$, where
$NH=X^{2/3}$. See also Friedlander and Iwaniec
\cite{FrI} for arithmetic conditions on the coordinates,
and Merikoski \cite[Theorem 1.3 and Remark 7.1, arXiv
version]{Mer} for sparse sets and the issue of small angles.
The determinant method for a weighted coordinate in
\cite{Mer} is an antecedent of the bilinear argument used
in \cite{Lines}. In the family $n^2+h$ studied by Grimmelt,
Merikoski, Pandey and Pascadi \cite{GMPP} the constant term
itself is averaged. An exceptional set for that average
could contain all the squares in the range we need.

The direct comparison is with \cite[Theorems 1.1 and 1.2]{Lines}.
There the arbitrary logarithmic saving for primes requires
$H\ge N^{427/1115+\delta}$. For the signs the threshold
$N^{1/3-o(1)}$ was already available, with subtraction
$C_A N\rho$ in the excess estimate. Here the prime asymptotic
reaches this threshold, the sign subtraction becomes
$C_A N\rho^2$, and the absolute means are smaller still.
The joint distribution of prime factors in \cite{Forms}
also gives sign information on families of quadratic forms.
The prime event in Theorem~\ref{th:lines} has probability
of order $1/\log N$ at a typical height and requires
resolution on that scale.

Two conditional comparisons concern the signs.
In \cite{Partners}, counting ordered factorizations weights
each $n$ by the divisor function of $n^2+m^2$. Under the
Riemann hypothesis for Gaussian Hecke characters one can then
let $H$ tend to infinity arbitrarily slowly. For a fixed
nonzero $m$, \cite{Offset} treats the unweighted signs under
hypotheses on zeros and ratios of Hecke functions. Here
each $n$ is counted once in the unrestricted sign sum,
and the height range is essential to the proof.

For sectors, Stucky \cite[Theorem 1.1]{Stu} proves an
asymptotic for angular width times norm length at least
$X^{7/10+\delta}$ in his notation. The corresponding
exponent in \cite[Theorem 1.5]{Lines} is $771/1115$.
Theorem~\ref{th:sector} keeps track separately of the shorter
side in angle and relative norm. The results of Harman
and Lewis \cite{HL} on existence near the real axis and
of Huang, Liu and Rudnick \cite{HLR} on almost all directions
address different quantifiers. For multiplicative functions
in sectors see Ku\'s \cite{Kus} and Burgin and Giannitsi
\cite{BG}. Our signs are evaluated on the rational integer
$\N z$. An inert prime contributes twice to $\Omega(\N z)$
for every occurrence in the ideal.

For comparison, Chandler \cite[Theorem B]{Chandler} obtains
an order of magnitude for a total prime count with the
smaller coordinate at most a constant times $\log p$.
An estimate for this total allows the primes to concentrate
on a subset of the lines. That argument uses the recent
zero theorems proposed in
\cite{OAI386,OAIERH}. Sharp zero information for angular
Hecke functions would give stronger results for total
sector counts by the explicit formula. A line weight also
introduces a varying finite character. We use classical
zero-free regions through \cite[Lemma 6.1]{Lines} and
mean estimates. No Riemann hypothesis or recent proof of
one is needed here.

\subsect{An example with four factors}
A strip at height scale $H$ occupies angular width
$\asymp H/N$ at radius $N$. Its angular expansion therefore
reaches types of size $N/H$ up to logarithmic factors.
For the moment suppress those logarithms and the radial
frequency. Write $K=N/H$ and take $H=N^{1/3}$.
A convolution identity for primes gives products of
normalized polynomials. Suppose that four smooth factors
each have norm length $P=X^{1/4}$. The usual mean square
on the square gives an upper bound of size
$1+K/P^2$ up to small losses. Even at $K$ a little below
$X^{1/3}$ this gives no saving. Theorem~\ref{th:fourth}
will give instead
\[
             \sum_\cE |U_P^\circ|^4\llg K/P^{4/3}.
\]
Thus any fixed power margin below $X^{1/3}$ suffices for
these four factors by H\"older. At equality the improvement
has run out. In this example a product of four primes of
norms near $X^{1/4}$ has to be counted directly.

Here is why the power $4/3$ appears. Square the modulus of
the smooth polynomial and think of a measure on fractions
$a/c$ of Gaussian integers with $|a|,|c|\asymp\sqrt P$.
Near the top angular frequencies we smooth in angle at
scale $1/K$ and in log radius at a larger scale $D/P$.
For a second fraction $b/d$ the determinant $ad-bc$ then
has modulus $O(D)$. The exact coincidences cost
$K/(PD)$ up to logarithms. A second cost from the nonzero
determinants is $KD^2/P^2$. Balancing them gives $D=P^{1/3}$.
For this balance to work we must sum angular harmonics of
orders up to about $KD/P$. At the central values this is
$P^{2/3}$, and the longest spectral coefficient has
absolute length about $P$, the $3/2$ power of this order.
The proof of \eqref{eq:fourcost} verifies the balance,
including a further term of size $(K/P^{4/3})^2$.
The estimate in an entire rectangle is needed both for
sectors and for products of unequal lengths.

\subsect{Two analytic steps}
Bruggeman and Motohashi \cite{BM} supply the inversion for
the complex Bessel kernel. Watt \cite{Watt} uses Kloosterman
sums in weighted fourth moments of Hecke zeta functions,
averaging type and height at a common scale.
Ji \cite[Theorem 1.1]{Ji} gives an asymptotic for a
shifted second moment with a smooth average over angular
types. See also Gao \cite{Gao} for shifted moments under
GRH. Our fourth moment is an upper bound for smooth
polynomials with separate type and height ranges. Wang and Li \cite[Theorem 1]{WL} study large values
over number fields with one scale bounding both parameters
at a complex place. In our application one of the two
parameters can remain logarithmic while the other grows
like a power.

We use the Kuznetsov formula and two integral representations
in Qi \cite{Qi}. In the spectral large sieve of
Theorem~\ref{th:spec}, one sequence is a convolution with
a smooth factor. Poisson summation in that factor on both
sides of a square leaves a quadratic form in two complex
variables. Its determinant is simultaneously restricted by
a congruence and by the archimedean integral. The resulting
count is the part of the proof that exploits the convolution.
Sections~\ref{sec:inv}--\ref{sec:frac} use this estimate for
the fourth moment. Sections~\ref{sec:hybrid}--\ref{sec:thin}
pass from polynomials to ideals and then to sectors.

\subsect{Why a second subtraction is necessary}
To estimate absolute errors one must put arbitrary bounded
coefficients on the lines. We split them into a short
periodic expansion on blocks and an orthogonal remainder,
as in \cite{Lines}. The angular calculation applies to the
periodic expansion. For the remainder we need two groups
each of norm length at least $Y_*=(N/H)L^{D_1}$, or a
free factor that long. Three prime lengths all just below
$Y_*$ may escape this grouping, since $Y_*^3$ can exceed
$X$. This is the second occurrence of the cube root.

The products of three primes that escape the grouping are
accessible to the angular argument. Conversely, the four
prime factors left by the fourth moment form two long pairs.
In Sections~\ref{sec:proj}--\ref{sec:finish} we subtract both
terms before testing the line weight and compute the local
factor on the quotient by a small ideal. This lets us take
the supremum over intervals before paying for either term.

One further point affects the size of the error. To apply the
fourth moment we remove small divisors from each of four
variables. If we allow for the largest possible change of
length at this step, the resulting prime ranges are too wide.
Instead we apply a smooth cutoff to each quotient. For one
small prime ideal of norm $p$ this gives a difference of two
cutoffs separated by $\log p$ in log norm, gaining a factor
$O(\log p/\ell)$ when $\log p$ is small. A Fourier integral
gives the corresponding gain at many primes simultaneously.
Section~\ref{sec:diff} shows that their combined cost on one
line is bounded even when the ordinate has many small prime
divisors.

\section{A spectral large sieve for a convolution}\label{sec:spec}

In this section lengths are \emph{absolute values}. A variable
of length $A$ runs through about $A^2$ Gaussian integers. We
need to test a long sequence on a portion of the spectrum
of $\mathrm{PGL}_2(\OO)$ of large type and small height. At
type $J$ the crucial length is $J^{3/2}$. The sequence will
have a smooth factor of length $J$.

\subsect{Spectral measure}
We use the normalization of Qi \cite[Sections 1 and 3]{Qi}.
Write $d\sigma$ for the following positive measure, with
coordinates $(t,p)$ and real coefficients $\lambda(n)$.
On the cuspidal spectrum the point $(\kappa_\pi,p_\pi)$ has
mass $1/L(1,\mathrm{Sym}^2\pi)$ and coefficients
$\lambda_\pi(n)$. On the continuous spectrum use
\[
  (t,p)=(2\kappa,4j),\quad
  \frac{\dd\kappa}{\pi|\zeta(1+2i\kappa,2j)|^2},\qquad
  \lambda(n)=\sum_{(d)(e)=(n)}\ang{4j}(d/e)|d/e|^{2i\kappa},
  \quad j\in\Z .
\]
Here $\zeta(s,j)=\sum_{(d)}\ang{4j}(d)|d|^{-2s}$ by
continuation, where $\ang{v}(z)=(z/|z|)^v$. All coefficients
depend only on the ideal. We sum sequences over nonzero
\emph{elements}, thus adding the coefficients of associates.
Put
\[
  \cL_{T,J}(a)=
    \int_{|t|\le T,\, |p|\le J}
       \bigg|\sum_n a_n\lambda(n)\bigg|^2\dd\sigma .
\]

\begin{thm}\label{th:spec}
Let $J\ge2$, $T\ge1$, $1\le A,b\le J^{C_0}$, $Y=Ab$ and
$L_J=\log(2J)$. Let $q$ be a positive integer at most
$L_J^{C_1}$, $\xi\in\OO$ and $V$ a smooth function supported
in a fixed compact subset of $\C^\times$. For
\[
 a_n=\sum_{u l=n} b_u V(l/A)\ei(\xi l/q),
 \qquad |b_u|\le1,\quad |u|\asymp b,
 \qquad \ei(z)=\exp(2\pi i\Re z),
\]
we have
\begin{equation}\label{eq:spec}
  \cL_{T,J}(a)
   \ll (T L_J)^C \norm{V}_{C^C}^2
             Y^2\big(J^3+Y^2+J b^4+J^2 b^2\big).
\end{equation}
The constants depend only on $C_0,C_1$ and the fixed supports.
Changing the lower bounds on $A,b$ by a fixed factor is harmless.
\end{thm}

For $A\le J$ and $b\le\sqrt J$ the parenthesis is $O(J^3)$.
For general coefficients at length $J^{3/2}$ the bound
of \cite[Theorem 1]{Qi} at height one has a term of order
$J^4$ up to small powers. Widening the height to $\sqrt J$
brings this down to $J^{7/2}$, still too large. We will use
both smoothness and the factorization of the coefficients.

\subsect{Kuznetsov in two forms}
Write, with $x^*$ the multiplicative inverse modulo $c$,
\[
 S(m,n;c)=\sum_{x\bmod c}^{*}
                   \ei((mx+nx^*)/c).
\]
For an even test $h(t,p)$ in the sense $h(-t,-p)=h(t,p)$,
entire and rapidly decreasing in horizontal strips as in
\cite[Lemma 4]{Qi}, set
\[
 H_0=\sum_p\int_\R h(t,p)(t^2+p^2)\dd t,\qquad
 H(z)=\sum_p\int_\R h(t,p)\cJ_{it,p}(z)(t^2+p^2)\dd t ,
\]
where $\cJ$ is the kernel of \cite[(3.2)]{Qi}. We recall its
precise form in Section~\ref{sec:inv}. The formula is
\begin{align}
 \int h(t,p)\lambda(m)\lambda(n)\dd\sigma
 &=\frac{\ind_{(m)=(n)}}{16\pi^3}H_0 \notag\\
 &\quad+\frac1{64\pi^3}\sum_{\epsilon=1,i}\ \sum_{c\ne0}
       \frac{S(m,\epsilon n;c)}{|c|^2}
       H\left(\frac{2\pi\sqrt{\epsilon mn}}c\right).
       \label{eq:kuz}
\end{align}
In particular the unit in the second argument of $S$ also
occurs under the square root.

For $T\le J$ use $h=\exp(-(t/D)^2-(p/J)^2)$ with
$D=T L_J^2$. Put $s=r+i\theta$ with $-\pi/2\le\theta\le\pi/2$,
and
\[
 k(r)=\sqrt\pi D\exp(-D^2r^2),\qquad
 v(\theta)=\sqrt\pi J\sum_{j\in\Z}\exp(-J^2(\theta+\pi j)^2).
\]
By \cite[Lemmas 5 and 6]{Qi}, $H(z)$ is the integral of
$\cos(2\Re(z\cosh s))$ against either of the weights
\begin{equation}\label{eq:kernels}
   -(k''v+kv'')\dd r\dd\theta,\qquad
   4|z|^2|\sinh s|^2kv\dd r\dd\theta .
\end{equation}
The second vanishes to order two at $s=0$. This will matter
when a quadratic form loses rank.

\begin{proof}[Start of the proof of Theorem~\ref{th:spec}]
Normalize a sufficiently high fixed norm of $V$ to one.
In this proof a factor $(TL_J)^C$ will be allowed, sometimes
denoted by $\ll_*$ in place of $\ll$. The ordinary divisor
bounds used below follow from
\begin{equation}\label{eq:divgauss}
   \sum_{0<|z|\le B}\tau(z)^j
      \ll_j B^2(\log(2B))^{2^j-1}\qquad(B\ge1).
\end{equation}
Indeed $\tau^j\le\tau_{2^j}$ on ideals, by encoding $j$
divisors prime by prime by the subsets containing each layer
of the exponent. Now count the last ideal trivially and sum
reciprocals of the other norms. Thus $\sum |a_n|^2\ll_*Y^2$,
also after adding associates. When $T>J$ the polynomial bound
of \cite[Theorem 1]{Qi} on a bounded number of annuli suffices
since $Y\le J^{2C_0}$. Take $T\le J$.

The Gaussian majorizes a constant on the spectral rectangle.
Use \eqref{eq:kuz} against $a_m\ov{a_n}$. The diagonal costs
$\ll_*J^3Y^2$. Fix $\epsilon$ and a block $|c|\asymp C$,
and put $Z=Y/C$, so $|z|\asymp Z$ in the kernel. We may
restrict $C$ to a fixed power of $J$. Indeed $H(z)\ll_* |z|^2$
by \eqref{eq:kernels}, and the Weil bound
\[
 |S(m,n;c)|\ll \tau(c)|(m,n,c)|\,|c|
\]
as in \cite[Section 2]{Qi} leaves a summable tail, bounded
per block by $\ll_*Y^7 C^{-1}\log(2C)$.

When $Z\le1$, $H$ and any fixed number of its derivatives
in $m/Y,n/Y$ on the supports are $\ll_* Z^2$ by the second
integral. The cosine removes the ambiguity of the root.
Separate the two variables by an absolutely convergent
Fourier series on fixed boxes, using smooth cutoffs. For
each term open $S$ and apply Cauchy in $x$. Extending each
square to all additive characters modulo $c$ gives
$\ll(C^2+Y^2)\sum |a_n|^2$ by orthogonality, as every class
contains $O(1+Y^2/C^2)$ elements. The sum of $|c|^{-2}$ in
the block is bounded. The cost is $\ll_* Z^2(C^2+Y^2)Y^2
\ll_*Y^4$. We treat $Z>1$ next.
\end{proof}

\section{The second pair of Poisson summations}\label{sec:quad}

The Kloosterman sums to which we will apply
Theorem~\ref{th:spec} themselves arise by Poisson summation.
Here we use Poisson again, this time \emph{inside the large
sieve}. For $Z>1$ it turns the oscillation of $H$ into a
constraint on a product of two dual frequencies.

\subsect{A quadratic form over the complex numbers}
Open $S$ in \eqref{eq:kuz} and put $m=ul$, $n=vl'$.
For fixed $u,v,c,x$ apply planar Poisson summation in $l,l'$.
The lattice $\OO$ is self-dual for $\ei(wz)$ with planar
Lebesgue measure. First take $q=1$. The dual coordinates
are
\begin{equation}\label{eq:dual}
 h\equiv-ux,\qquad k\equiv-\epsilon vx^*\pmod c,\qquad
 g=\epsilon uv,\qquad d=hk-g\equiv0\pmod c .
\end{equation}
Use $l=A z_1^2$, $l'=A z_2^2$ in the integrals. Each map
is two-to-one with Jacobian $4A^2|z_j|^2$. The two
exponentials of the cosine give equal integrals by changing
$z_1$ to $-z_1$. With the factor $A^4$ removed the phase is
\begin{equation}\label{eq:quad}
 \ei\left(\frac A c
    (-h z_1^2-k z_2^2+2\sqrt g\cosh(s)\,z_1z_2)\right).
\end{equation}
The smooth factors are supported where $|z_1|,|z_2|\asymp1$.
For the second weight in \eqref{eq:kernels} the factor
$|z|^2/Z^2$ is included in these smooth factors. Their
fixed derivatives are bounded.

For general $q$ the two coordinates are
$q c h_0-qux-\xi c$ and $q c k_0-q\epsilon vx^*+\xi c$
with $h_0,k_0\in\OO$. Use \eqref{eq:quad} with $A/q$,
$qu,qv$ in place of $A,u,v$ and the new $g$. The
congruences \eqref{eq:dual} still hold for these data. After
taking absolute values we may relax to just those congruences.
The prefactor $A^4$ changes relative to the new scale by
$q^4$, $b$ becomes $qb$, and $Z$ is unchanged. The proof
below only needs the product $Ab$ and $b\gg1$ in the counts.
All losses polynomial in $q$ are allowed. We therefore
continue with \eqref{eq:dual}.

Each Fourier integral, including the integration in $s$, is
the same for either version of \eqref{eq:kernels}. Thus we
can choose the version separately for each pair $(h,k)$.
In either case we may restrict to
\begin{equation}\label{eq:sstrip}
   |r|\le L_J^{-1},\qquad |\theta|\le L_J/J
\end{equation}
with a negligible error for large $J$. To justify this even
after Poisson summation, take four derivatives in each of
the original scaled plane variables to sum the absolute
Fourier tails. The cost is polynomial in $J$ times
$O(\exp(C'|r|))$, by the supports and the previously imposed
polynomial ranges. Local branches of the root suffice since
the cosine is even. The Gaussian tails dominate this cost to
any power of $J$. On \eqref{eq:sstrip} the weights in
\eqref{eq:kernels} after removing the smooth factors are
bounded in absolute value, respectively, by
\begin{equation}\label{eq:2cost}
       \ll_* J^2\,J\dd\theta\dd r,\qquad
       \ll_* Z^2|\sinh(s)|^2\,J\dd\theta\dd r .
\end{equation}

\subsect{The integration in the two planes}
First take $|h|,|k|\asymp b$ on sufficiently wide fixed
annuli. Completing the square in $z_1$ leaves the term
\[
  \frac{A}{ch}\big(g\sinh^2(s)-d\big)z_2^2 .
\]
The translated square has coefficient of absolute value
$\asymp Z$. Its integral in the first plane is $O(Z^{-1})$
with the same bound for any fixed number of $z_2$ derivatives
on the translated amplitude. Indeed the real part of a
nonzero complex multiple of $z_1^2$ has two opposite nonzero
Hessian eigenvalues. Rotate and apply the one-dimensional
second derivative estimate twice, differentiating the
amplitude for the second application. The translation
has bounded derivatives. In the other plane $|z_2|\gg1$,
so integration by parts gives in total
\begin{equation}\label{eq:detdecay}
  \ll \frac{A^4}{Z}
                (1+Z|d/g-\sinh^2(s)|)^{-10},
\end{equation}
before the weights \eqref{eq:2cost}. Outside the annuli,
with $D_1\asymp1+(|h|+|k|)/b$ dyadic, at least one complex
first derivative in \eqref{eq:quad} has size $\gg ZD_1$.
For a large coordinate the square dominates and for a small
one with both bounded by a fixed multiple of $b$ the cross
term dominates. Repeated integration by parts using the
second weight gives
\begin{equation}\label{eq:far}
           \ll_* A^4 Z^2(ZD_1)^{-20}
\end{equation}
including the $s$ integral. We give counts for both estimates.

\begin{lem}\label{lem:det}
Suppose $|u|,|v|,|h|,|k|\asymp b$, $|c|\asymp C$.
Count the tuples $(u,v,h,k,c,x)$ satisfying \eqref{eq:dual}
with $x$ a unit modulo $c$. For $d=0$ the count
weighted by $|c|^{-2}$ is $\ll_* b^4$. For $d\ne0$,
$|d/g|\asymp R^2$ and $|\Im(d/g)|\le W$, the unweighted
count is
\begin{equation}\label{eq:count}
                 \ll_* b^4 R^2(b^4 W+b^2).
\end{equation}
\end{lem}

\begin{proof}
The multiplicity of $x$ is at most $|t|^2$, where
$t=(u,v,c)$. Indeed $x$ is fixed modulo $c/(c,u)$ and
$x^*$ modulo $c/(c,v)$, so $x$ is fixed modulo the least
common multiple of these two moduli. For $hk=g$ there are
at most $4\tau(u)\tau(v)$ choices. The estimate
\[
 \sum_{|u|,|v|\asymp b}|(u,v)|^2\tau(u)\tau(v)\ll_* b^4
\]
follows on summing over common divisors $t$, since
$\sum_{|t|\ll b}\tau(t)^2/|t|^2\ll_*1$ by
\eqref{eq:divgauss}. This proves the first assertion.

For $d\ne0$ the same $t$ divides $h,k$. Divide the four
variables and $c$ by $t$. The reduced congruences imply
$c/t\mid d/t^2$, a stronger condition than $c\mid d$ alone.
Use the letters $g,d$ for the reduced products and difference
and put $b_1=b/|t|$. Having paid $|t|^2$, it suffices to sum
\[
 \tau(g)\tau(d)\tau(g+d),\qquad
 |g|,|g+d|\asymp b_1^2,\quad |d|\asymp b_1^2 R^2,\quad
 |\Im(d/g)|\le W .
\]
The factors of four for units are harmless. Bound this product
by the sum of the three cubes. For fixed $g$ a disk cut by a
strip contains $\ll R^2(b_1^4 W+b_1^2)$ choices of $d$,
by covering with unit squares and using $b_1^2R^2\gg1$.
For fixed $g+d$ the same estimate holds since
$\Im(d/(g+d))=\Im(d/g)|g/(g+d)|^2$. For fixed $d$ the
strip in $g$ has width $O(b_1^2W/R^2)$, so there are
$\ll b_1^4 W/R^2+b_1^2$ choices. Summing each cube by
\eqref{eq:divgauss}, and using $R\ll1$, gives
$\ll_* b_1^4 R^2(b_1^4W+b_1^2)$. The weighted sum over
$t$ converges after extracting \eqref{eq:count}.
\end{proof}
\begin{proof}[Conclusion of the proof of Theorem~\ref{th:spec}]
Split \eqref{eq:detdecay} according to
$1+Z|d/g-\sinh^2(s)|\asymp M$ dyadic. For $d=0$ we have
$|\sinh(s)|^2\ll M/Z$ and $|r|\ll\sqrt{M/Z}$. The second
weight in \eqref{eq:2cost} integrates to
$\ll_* M^{3/2}\sqrt Z$. By Lemma~\ref{lem:det}, after
summing $M$ the cost is $\ll_* A^4 b^4/\sqrt Z\le Y^4$
up to allowed factors.

For $d\ne0$ take $R$ as in the lemma. For fixed $\theta$ the
length in $r$ is $O(M/(ZR))$. In fact $\sinh s$ is within
$O(M/(ZR))$ of one of the two square roots of $d/g$ since
the other distance is $\gg R$, and its real part has
derivative bounded below. Also
\[
  |\Im(d/g)|\ll L_J M/U,\qquad U=\min(Z,J),
\]
by \eqref{eq:sstrip}. Use the cheaper of the two bounds
\eqref{eq:2cost}, at cost $\ll_* U^2$ per unit of $r$.
By \eqref{eq:count} the contribution is
\begin{align*}
 &\ll_* \frac{A^4}{Z M^{10}}
         \frac{U^2 M}{Z R}\frac{b^4}{C^2}
                    R^2(b^4 M/U+b^2)\\
 &\ll_* M^{-8} Y^2 R(U b^4+U^2 b^2).
\end{align*}
The sums over $M$ and $R$ converge with the asserted bound.

It remains to sum \eqref{eq:far}. With $hk\ne0$ and $d=0$
the previous $b^4$ bound still holds. If $hk\ne0$ and
$d\ne0$ divide by $t$ as in the lemma. For fixed reduced $g$,
Cauchy and \eqref{eq:divgauss} give
\[
 \sum_{\substack{0<|d|\ll D_1^2 b_1^2\\g+d\ne0}}
       \tau(d)\tau(g+d)\ll_* D_1^5 b_1^4 ,
\]
where one power of $D_1$ absorbs logarithms. Summing
$\tau(g)$ and restoring the common factor gives
$\ll_*D_1^5 b^8/C^2$ including $|c|^{-2}$.
For $h=0$ we have $c\mid u$ and $C\ll b$. For fixed $c$
there are $O(C^2)$ choices of $x$, $O(b^2/C^2)$ of $u$,
$O(b^2)$ of $v$ and $O(D_1^2 b^2/C^2)$ of $k$ by the
congruence. The weighted count is $\ll D_1^2 b^6/C^2$.
The case $k=0$ is identical with the coordinates interchanged.
These estimates suffice in \eqref{eq:far} since
$A^4 b^8/C^2=Z^2 Y^2 b^4$ and $Z>1$. Summing the
logarithmically many modulus blocks proves \eqref{eq:spec}.
\end{proof}

\section{One spectral band for each harmonic}\label{sec:inv}

The determinant calculation below will produce the test
\[
        f_m(z)=\ang{-2m}(z)F(|z|/Z),\qquad |m|\asymp J,
\]
where $F\in C^\infty_c((0,\infty))$ has fixed support.
Here $J$ is large, $J^{-C_0}\le Z$ and $Z^2\le J$. The
inverse transform is concentrated at $|p|=|m|+O(1)$ and
small height. Summing these transforms before Cauchy's
inequality will allow a single use of the spectral large
sieve on each sequence.

\subsect{Conventions for inversion}
For opposite choices of arguments for $z$ and $\ov z$ put
\[
 I_{\nu,p}(z)=J_{\nu-p}(z)J_{\nu+p}(\ov z),\qquad
 \cK_{\nu,p}(z)=\frac{I_{-\nu,-p}(z)-I_{\nu,p}(z)}{\sin\pi\nu},
\]
\[
 Kf(\nu,p)=\int_{\C^\times}\cK_{\nu,p}(z)f(z)
                         \frac{\dd\Re z\dd\Im z}{|z|^2}.
\]
Thus $\cJ_{\nu,p}=2\pi^2\cK_{\nu,-p}$ in the notation of
\eqref{eq:kuz}, by \cite[(3.1)--(3.2)]{Qi} and
\cite[(6.21), (7.21)]{BM}. For even $f\in C^\infty_c(\C^\times)$
take $h(t,p)=Kf(it,-p)$. Then
\begin{equation}\label{eq:inv}
              H_0=0,\qquad H(z)=8\pi^2 f(z)
\end{equation}
by \cite[(10.2), Theorem 11.1 and Lemma 11.1]{BM}. Indeed
their transform $B$ has prefactor $1/(8\pi i)$ with
$\dd\nu=i\dd t$, and $2\pi BKf=f$.
Only this direction of inversion is used.

For clarity, $h$ has the required simultaneous evenness
and is entire since at integer $\nu$ the two Bessel products
agree. On any fixed vertical strip in $\nu$, for $z$ in a
compact subset of $\C^\times$, $\cK_{\nu,p}$ is polynomially
bounded in $1+|\nu|+|p|$. Indeed off disks of radius $1/4$
about the integers, reflection and Stirling's formula bound
the leading coefficients in the power series after division
by $\sin\pi\nu$. In the remaining series the inverse rising
factorials of order $j$ cost at most $4^j$ besides $1/j!$.
Use the maximum principle in the disks. The operator
\[
             \cD=(z\partial_z)^2+z^2
\]
is its own bilinear transpose for the displayed multiplicative
measure and has eigenvalue $(\nu-p)^2$ on $\cK_{\nu,p}$.
Repeated transposition gives rapid decay on every such strip.
This verifies the test condition in \eqref{eq:kuz}.

\begin{lem}\label{lem:inv}
For every $D>0$, when $|p|\asymp J$,
\begin{equation}\label{eq:loc}
 |Kf_m(it,p)|\ll_D J^{-1}
           (1+|t|+\big||p|-|m|\big|)^{-D}.
\end{equation}
Outside a fixed enlarged annulus in $p$ the bound is
$O_D((J+|p|+|t|)^{-D})$. The bounds cost a fixed seminorm
of $F$, depending on $D$ and the fixed ranges.
\end{lem}

\begin{proof}
We first show $|\cK_{it,p}(z)|\ll J^{-1}$ for
$|z|\asymp Z$, $p_0=|p|\asymp J$. For the term coming
from $I_{\nu,p}$, the modulus of the initial coefficient
including the sine denominator is
\[
     \frac{|z/2|^{2\Re\nu}}{\pi}
       \left|\frac{\Gamma(p_0-\nu)}{\Gamma(1+p_0+\nu)}\right|.
\]
It is $\ll J^{-1}$ on the imaginary axis and also on
$|\nu|=1/L_J$, since $|\log Z|\ll L_J$. On the imaginary
axis outside this small circle, and on the circle, we have
for an absolute $\gamma>0$
\[
 |(1+\nu+p_0)_j|\ge(\gamma p_0)^j,\qquad
 |(1+\nu-p_0)_j|\ge(\gamma p_0)^j L_J^{-\ind_{j\ge p_0}} .
\]
For $j<p_0$ use the geometric mean of the largest $j$
integers below $p_0$. For $j\ge p_0$ use
$(p_0-1)!(j-p_0)!|\nu|$ up to a constant per factor, and
$\binom j{p_0}\le2^j$. The exponential series with argument
$O(Z^2/p_0)$ absorbs the extra $L_J$ on its tail $j\ge p_0$.
The same reasoning applies to $I_{-\nu,-p}$. Apply the
maximum principle inside the circle to the difference
divided by the sine.

For all $p$ we also have $\cK_{it,p}(z)\ll 1+|\log Z|$
by \cite[Theorem 12.1]{BM}. In its integral with measure
$\dd y/y$ use $|J_{2p}(x)|\ll\min(1,x^{-1/3})$ uniformly
in the integer order. This follows by the second and third
derivative tests on fixed pieces of the circle integral.
Outside $1/2\le y\le2$ the Bessel argument is comparable
to $Z\max(y,1/y)$.

Finally transpose $(\cD-m^2)^j$ onto $f_m$. Each application
costs $O_j(J+Z^2)=O_j(J)$ in the amplitude, since
$z\partial_z=(r\partial_r-i\partial_\theta)/2$ in polar
coordinates and each multiplication by $z^2$ shifts the
angular order by only two. The modulus of the spectral
divisor for one application is
\[
   |(it-p)^2-m^2|\asymp
          (|t|+\big||p|-|m|\big|)(|t|+|p|+|m|).
\]
Using either the original integral or sufficiently many
transpositions gives both assertions.
\end{proof}

\begin{cor}\label{cor:klo}
Let $\alpha,\beta$ have the form in Theorem~\ref{th:spec},
with lengths $Y_1,Y_2$ respectively. For $\alpha$ take
$b=1$ and $A\ll J L_J^{C_1}$, and for $\beta$ take
$A\ll J$ and short length $b$. Suppose $\beta$ is invariant
under units. Then
\begin{align}
 &\sum_{|m|\asymp J}
  \left|\sum_{h,n}\alpha_h\beta_n
       \sum_{c\ne0}\frac{S(h,n;c)}{|c|^2}
                   f_m(2\pi\sqrt{hn}/c)\right| \notag\\
 &\hspace{35mm}\ll L_J^C J^2 Y_1Y_2(1+b^2/J).
 \label{eq:corK}
\end{align}
Here the weights are fixed across $m$ and the bound is
multiplied by a fixed seminorm of each smooth function.
\end{cor}

\begin{proof}
Average the expression inside the absolute value with its
copy after replacing $n$ by $in$. This gives exactly the
two unit terms in \eqref{eq:kuz}. Apply \eqref{eq:inv}
for each $m$. In the spectral integral we can now take
absolute values and sum the transforms. By
Lemma~\ref{lem:inv}, for $|p|\asymp J$ their sum is
$\ll_D J^{-1}(1+|t|)^{-D}$ for any fixed $D$. On each
dyadic height interval use Cauchy with respect to the
positive measure and Theorem~\ref{th:spec}. Apart from
powers of $T L_J$, the two square roots cost $J^{3/2}Y_1$
and $J^{3/2}Y_2(1+b^2/J)$. Take $D$ larger than the fixed
power of $T$. Outside the enlarged annulus use the second
bound of Lemma~\ref{lem:inv} and the polynomial bound
of \cite[Theorem 1]{Qi} on dyadic rectangles and annuli.
All lengths are polynomial in $J$, so this part is negligible.
\end{proof}

\section{A fourth moment in a frequency rectangle}\label{sec:moment}

From now on a polynomial of length $P$ has \emph{norm}
$\asymp P$. Let $X$ be large, $L=\log X$, and write
$\llg$ for a bound allowing a factor $L^C$ with fixed $C$.
The modulus $q$ is a positive integer $\le L^{C_0}$.
For a character $\omega$ modulo $(q)$, extended by zero off
the units, use admissible integers $k$, meaning
$\omega(i)i^k=1$. Put
\[
  \psi_k((z))=\omega(z)\ang{k}(z),\qquad
  U_P(k,t)=\frac1P\sum_{\afr}\psi_k(\afr)(\N\afr)^{-it}
                                   W(\N\afr/P).
\]
Here $W$ has fixed compact support in $(0,\infty)$ and its
derivatives of each fixed order are $\llg 1$. The sum equals
one fourth of the corresponding element sum. For the trivial
finite group at $q=1$ the character is one everywhere.
We subtract the zero frequency in planar Poisson summation,
writing
\begin{equation}\label{eq:origin}
 U_P^\circ=U_P-I_P,\qquad
 I_P(k,t)=
   \frac{\pi\ind_{k=0}}{4q^2}\sum_{r\bmod q}\omega(r)
                         \int_0^\infty W(y)(Py)^{-it}\dd y .
\end{equation}
This convention will isolate the principal character even
for products. Say that a set $\cE$ of $(k,t)$ is spaced
if the heights for a common $k$ have mutual distance at
least one. Use the rectangle
\[
     |k|\le M,\qquad |t|\le T,\qquad M,T\ge1,\qquad
                 K=MT,\quad Q=\max(M,T).
\]

\begin{thm}\label{th:fourth}
For fixed $\sigma>0$ and $X^\sigma\le K\le X$, $1\le P\le K$,
uniformly for spaced sets in the rectangle,
\begin{equation}\label{eq:fourth}
                    \sum_\cE |U_P^\circ|^4\llg K P^{-4/3}.
\end{equation}
\end{thm}

For long sides we will use a more precise estimate. Either
coordinate can be the larger one. Constant factors in the
dimensions of a band are allowed.

\begin{prop}\label{prop:band}
Let $X^\sigma\le P,R\le X$ and let $\cE$ be spaced with
$\max(|k|,|t|)\asymp R$ and $\min(|k|,|t|)\ll K/R$.
For $R\le K$ the following bounds hold, with no restriction
$P\le K$.
\begin{equation}\label{eq:band}
 \sum_\cE |U_P|^4\llg
 \begin{cases}
 R P^{-4/3}, & P\le R\le P^{4/3}L^{-10},\quad K\le P^{5/3},\\
 R^{-1/3}+K/R^2,& R\le P,\quad K\le R^2.
 \end{cases}
\end{equation}
\end{prop}

\begin{proof}[Deduction of Theorem~\ref{th:fourth}]
We recall two estimates from \cite[Lemmas 4.1 and 5.1]{Lines}.
A normalized polynomial of length $P$ with bounded coefficients
has second moment $\llg 1+K/P$. The same holds for a
coefficient bounded by a fixed ideal divisor function with
an additional $P^\eps$, for any $\eps>0$. For a smooth weight
the pair $(1/6,2/3)$ gives
\begin{equation}\label{eq:point}
         |U_P^\circ(k,t)|\llg (2+|k|+|t|)^{1/3}P^{-1/2}.
\end{equation}
To see the last estimate with our convention, for
$2+|k|+|t|\le c\sqrt P/q$ use Poisson on each residue
class. The zero term is \eqref{eq:origin}, and at every other
dual point the phase gradient in scaled coordinates is
$\gg \sqrt P/q$ times the size of that point. Integration
by parts gives any power saving in $\sqrt P/q$ with
logarithmic losses. Above this range the rapidly decreasing
integral at $k=0$ is absorbed by the first term of the
exponent pair bound.

If $P\le K^{3/5}$, use the second moment on the square.
The cost $\llg P^\eps(1+K/P^2)$ suffices for small fixed
$\eps$, and $\sum_\cE |I_P|^4\llg 1$ by spacing. Otherwise
$P>K^{3/5}$. If $Q\ge P^{4/3}L^{-10}$, use the long
coordinate alone on the square, giving
\begin{equation}\label{eq:oneside}
               \sum_\cE |U_P|^4
                    \llg (K/Q)(1+Q/P^2).
\end{equation}
For $Q=T$ group ideals by norm and use the mean square on
logarithms of integers separated by $\gg P^{-2}$. The
grouped coefficients before normalization are bounded by
a divisor function of the norm up to logarithms. For $Q=M$
use the angular mean square on primitive rays
\cite[Lemma 5.3]{Lines} at each height. In both cases
Sobolev on disjoint unit intervals gives the spaced estimate.
Differentiate the square after multiplying by $P^{2it}$,
so the inserted logarithms are bounded. Equation
\eqref{eq:oneside} suffices since now $K/P^{4/3}\ge L^{-10}$.

We may thus take $Q<P^{4/3}L^{-10}$. For frequencies of
size at most $P$, multiply the second moment by $O(P^{-1/3})$
up to logarithms using \eqref{eq:point}. This suffices since
$K\ge P$. Above $P$ use the first line of \eqref{eq:band}
on dyadic bands (labeled by their lower endpoint), since
$K<P^{5/3}$. The integral in \eqref{eq:origin} is negligible
there. This proves the theorem.
\end{proof}

\subsect{Two widths for a quotient}
We prove Proposition~\ref{prop:band}. Split the band according
to its larger coordinate, and put
\[
 \eta=P/R,\qquad
 D=\begin{cases}
       P^{1/3},&R\ge P,\\
       \min(P^{1/3}\eta^{2/3},PR/K),&R\le P .
    \end{cases}
\]
At $R=P$ use the choice for the applicable line of
\eqref{eq:band}. In particular
\begin{equation}\label{eq:width}
  D\ge\max(1,\eta),\quad DK/(PR)\le1,\qquad
  D^2/(P\eta)\le\max(L^{-10},R^{-1/3}).
\end{equation}
On $\C^\times$ use Haar measure in angle and log radius.
Write $W_a=W(|a|^2/P)$ and form the measure
\[
 \mu=P^{-2}\sum_{a,c\ne0} W_a\ov{W_c}\,
                 \omega(a)\ov{\omega(c)}\,\delta_{a/c}.
\]
Its transform at $(k,-2t)$ is $16|U_P|^2$ in the convention
of pairing with $\ang{k}(z)|z|^{-2it}$.
Convolve with a product $G$ of two compactly supported bumps,
periodized in angle, dilated with $L^1$ normalization to
widths $\eta/P,D/P$ in the large and small frequency
coordinates respectively. In the first coordinate use the
derivative of a fixed small bump of mass one before dilation.
In the second use a small bump of mass one. By
\eqref{eq:width}, choosing supports sufficiently small makes
$|\wh G|$ bounded below on the band. The first factor has
mean zero. Its transform is the transform of the original
bump times a constant multiple of the scaled frequency,
whose modulus stays between two positive constants.
We have
\begin{equation}\label{eq:smoothed}
                  \sum_\cE |U_P|^4\ll \norm{\mu*G}_2^2 .
\end{equation}
Indeed the log radius support has bounded length. At fixed
$k$ the spaced exponentials there satisfy Bessel's inequality,
by bounding Gram row sums with a smooth majorant of the
interval. Then use Parseval in angle.

\subsect{The finite part}
Use the exact formula
\[
 \omega(a)\ov{\omega(c)}=
       \sum_{r\bmod q}^{*}\omega(r)\ind_{a\equiv rc\bmod q}
                                             \ind_{(c,q)=1}.
\]
Detect the last condition by M\"obius inversion. The divisor
$v\mid q$ extracted from $c$ also divides $a$ and leaves
the quotient unchanged. Divide $P,\eta,D$ by $|v|^2$ and
write $Q_*=q/v$ for the resulting Gaussian modulus. The
widths, and $D^2/(P\eta)$, are unchanged. By the triangle
inequality it suffices to estimate \eqref{eq:smoothed} with
the single condition $a\equiv rc\bmod Q_*$ and without the
characters. All normalization changes and the number of
summands cost only powers of $L$. Until the final bounds,
$P,\eta,D$ denote the rescaled parameters. In particular
$D\gg L^{-O(1)}$, $D\ge\eta$ and $D/P$ is small by a fixed
power of $X$.

\section{From two fractions to Kloosterman sums}\label{sec:frac}

We complete the proof of Proposition~\ref{prop:band}. Opening
the norm in \eqref{eq:smoothed} gives two fractions $a/c,b/d$
with $a=rc+Q_* A$, $b=rd+Q_* B'$. Put
\[
  \Delta=ad-bc=Q_*(Ad-B'c).
\]
The product of autocorrelations of the bumps is evaluated at
the two coordinates of
\begin{equation}\label{eq:logdet}
             \clog(ad/(bc))=-\clog(1-\Delta/(ad)),
\end{equation}
divided by their widths. We use the local logarithm near one.
Thus $|\Delta|\ll D$ and the normalizing factor is a constant
times $(P^2 D\eta)^{-1}$. For each $\Delta$ at most
$\llg P^2$ quadruples occur, by Cauchy applied to
$\sum_{|n|,|n-\Delta|\asymp P}\tau(n)\tau(n-\Delta)$ and
\eqref{eq:divgauss}. The terms $|\Delta|\ll\eta$, including
zero, therefore cost
\begin{equation}\label{eq:smalldet}
                     \llg (D\eta)^{-1}+\eta/D .
\end{equation}
In the rest, replace the radial weight of $b$ by the weight
at $ad/c$. The cost is $\llg D^2/(P\eta)$ since each change
is $\llg D/P$ and the support may be enlarged by a constant.
We retain \eqref{eq:logdet} exactly.

\subsect{Expanding only the angle}
Use a smooth dyadic partition $|\Delta|\asymp B\ll D$ with
$B\gg\max(1,\eta)$. A smooth transition to the small
determinants is covered by \eqref{eq:smalldet}. Expand the
product of autocorrelations in the angle $\phi=\arg(ad/\Delta)$.
For the Fourier coefficient $C_m$ of $\exp(im\phi)$, with any
fixed number of logarithmic derivatives in $|ad|/P,|\Delta|/B$,
\begin{equation}\label{eq:harmonics}
     C_m\ll_j \frac{\eta}B(1+|m|\eta/B)^{-j},\qquad
                   |C_0|\ll (\eta/B)^2 .
\end{equation}
For the second bound we need no derivatives. In fact the
narrow coordinate in \eqref{eq:logdet} divided by $B/P$ is
a sinusoid of amplitude $\asymp1$ plus $O(B/P)$ in every
fixed smooth norm. If $\eta/B$ is small, its two simple zeros
have derivatives $O(B/P)$ of positive orders in the normalized
moduli, since the leading zeros are fixed. In each neighborhood
use the narrow coordinate divided by $\eta/P$ as variable.
The Jacobian is $O(\eta/B)$, with relative variation
$O(\eta/B)$, and the wide argument varies by $O(\eta/D)$.
Subtract the central value of this product of Jacobian and
wide weight, using mean zero of the narrow autocorrelation.
This proves the bound for $C_0$. For derivatives of the other
coefficients one can work directly on the two arcs of length
$O(\eta/B)$. The differentiated narrow argument in the
modulus variables is bounded there since $B/P\ll\eta/B$.
Each angle derivative costs $O(B/\eta)$. Integration by
parts proves the first bound. When $\eta/B$ is bounded below
the assertions follow by smoothness.

We need a cutoff with only logarithmic loss. Choose the
original bumps from fixed dilates of $\exp(-1/(1-x^2))$
on $|x|<1$, extended by zero. The $j$th derivatives of
these functions, their first derivatives and the resulting
autocorrelations are bounded by $C^{j+1}(j!)^2$.
For the bump use Cauchy's formula on circles of radius
a small constant times $1-|x|$, where the modulus is
$\ll\exp(-c/(1-|x|))$. The inner arguments have derivatives
of order $j\ge1$ bounded by $C^{j+1}j! B/\eta$ by the
logarithm series. The chain rule gives the bound
$C^{j+1}(j!)^2(B/\eta)^j$ for the composite product, by
summing over the compositions of $j$. Thus we can restrict to
\begin{equation}\label{eq:gevrey}
                         |m|\le L^4 B/\eta
\end{equation}
with an error smaller than any power of $X^{-1}$, by taking
$j$ a small constant times $\sqrt{|m|\eta/B}$ in integration
by parts. Only the two kernel functions require this choice.
By \eqref{eq:harmonics} the mode zero costs $\llg\eta/D$
per block. For each other mode factor out $\eta/B$.
The new denominator is $P^2 B D$ and the phase is
$\ang{m}(ad/\Delta)$.

\subsect{The common divisor and the two rotations}
Take a fixed generator $u$ of $(A,c)$ and write
\[
 A=uA_0,\quad c=uC,\quad a=ux,\quad x=rC+Q_*A_0,
            \quad\Delta=Q_*uw,\quad U=|u|,\quad q_*=|Q_*|.
\]
Then $(A_0,C)=1$ and the entire remaining condition on $d$
is $A_0d\equiv w\bmod C$ since $B'=(A_0d-w)/C$. In
particular $U\ll B/q_*$, $|C|\asymp\sqrt P/U$ and
$|w|\asymp B/(q_*U)$. No inversion of $Q_*$ is necessary.

For fixed $C,w$ apply Poisson in $A_0,d$ on classes modulo
$C$. Change variables from $A_0$ to $x$ and scale $x,d$ by
$\sqrt P/U,\sqrt P$. For dual variables $h,l\in\OO$ the
arithmetic factor and prefactor are
\begin{equation}\label{eq:pref}
   \frac{P^2}{U^2 q_*^2 |C|^4}\,
                \ei(hr/Q_*)\,S(h,lw;C).
\end{equation}
In particular the translation no longer involves $C$. The
normalized integral has phase
\[
 \ang{m}\big(z_1z_2/(Q_* w)\big)
      \ei(-s_1 z_1-s_2 z_2),\qquad
 s_1=\frac{\sqrt P h}{U Q_* C},\quad
 s_2=\frac{\sqrt P\,l}{C}.
\]
The amplitude is radial in each variable and has fixed
derivatives $\llg1$ in the scaled radii and in
$|C|U/\sqrt P, |w|q_*U/B$, by \eqref{eq:harmonics}.
Since $m\ne0$, either axis $hl=0$ gives zero.

For $0<|m|\le P^{1/200}$ truncate at $|h|\le q_* P^{1/100}$,
$|l|\le P^{1/100}/U$ by integration by parts. The omitted
part is negligible to any fixed power, since $P$ is large by
a fixed power of $X$ up to logarithms. For fixed $\Delta,u$
the prefactors without $S$ sum over $C$ to $O(P/q_*^2)$
in absolute value. There are $O(q_*^2P^{4/100})$ pairs
$h,l$ and Weil gives $|S(h,lw;C)|\ll P^{1/2+1/100+o(1)}$
since $h\ne0$. There are $O(B^2)$ choices of $\Delta$ and
$P^{o(1)}$ divisors $u$ per choice. Including all these
modes and the denominator $P^2 B D$ costs at most
$P^{-1/2+11/200+o(1)}$, which suffices for both bounds.

For $P^{1/200}\ll |m|\asymp J\ll L^4 B/\eta$ rotate each
$s_j$ to the positive real axis. The remaining angular factor
is exactly
\begin{equation}\label{eq:rotation}
 \ang{m}(1/(Q_*w))\ang{-m}(s_1s_2)
     =\ang{m}(C^2/(hlw))
     =\ang{-2m}(2\pi\sqrt{hlw}/C).
\end{equation}
The cancellation of both the modulus and the common factor
from the angular variable is why we took $(A,c)$ above.
For real frequency $\tau>0$ the phase
$m\arg z-2\pi\tau\Re z$ has only the critical point
$-im/(2\pi\tau)$. The Hessian determinant after dividing
the phase by $|m|$ there is $-|z|^{-4}$. Smoothly restrict
$|s_1|,|s_2|\asymp J$ by integration by parts outside fixed
enlarged annuli. Tails decay to arbitrary order in $J$ and
also in the largest frequency when it exceeds a large
constant times $J$. On the annuli stationary phase in the
two planes gives $J^{-2}$ times a function with fixed
derivatives $\llg1$ in the remaining normalized parameters
including $|s_j|/J$. For the derivative assertion first
rescale each plane by $\tau/|m|$, which leaves the critical
phase independent of $\tau$. The ordinary stationary phase
estimate on a compact support then applies also to the
differentiated amplitudes \cite[Theorem 7.7.5]{Horm}.
\subsect{Using the same sequences for all the harmonics}
Write $Z=J\sqrt{B/P}$. Use four coordinates in fixed compact
subintervals of $(0,\infty)$, given by
\[
  \frac{|h|}{q_*J},\qquad \frac{|l|U}{J},\qquad
  \frac{|w|q_*U}{B},\qquad
  \frac{|2\pi\sqrt{hlw}/C|}{Z}.
\]
They recover $|C|U/\sqrt P$ and all the normalized radii
smoothly. Take $|C|^{-2}$ into the sum over $C$ in
\eqref{eq:pref}. The prefactor is now $P/(q_*^2 J^2)$
up to a smooth function. Expand the remaining amplitude on
fixed boxes in the logarithms of the four variables, with
fixed smooth cutoffs. The Fourier coefficients depend on
$m$ and are $\llg (1+|\mathbf j|)^{-D'}$ for any fixed
$D'$ and index $\mathbf j\in\Z^4$. At fixed index the four
separate functions are \emph{independent of $m$}. Their
seminorms grow at most polynomially in $|\mathbf j|$.

Apply Corollary~\ref{cor:klo} with the last function for
$F$, using \eqref{eq:rotation}. Indeed
\[
  Z^2/J=JB/P\ll L^4 D^2/(P\eta)=o(1)
\]
by \eqref{eq:width}, and $P$ and all lengths are bounded by
fixed powers of $J$. The first sequence has length $q_*J$
and twist $\ei(hr/Q_*)$, with integer denominator $q_*^2$
after rationalization. The other sequence, in $n=lw$, is the
convolution of radial weights of lengths $J/U$ and
$B/(q_*U)$, hence invariant under units. Empty blocks are
discarded. The corollary costs
\[
   \llg J^2(q_*J)\frac{JB}{q_*U^2}(1+B^2/J)
\]
after summing the separated terms with $D'$ sufficiently
large. Multiplying by $P/(q_*^2 J^2)$, summing $U^{-2}$
over $u$, and dividing by $P^2 B D$ gives
\[
 \llg \frac{J^2+JB^2}{PD}
       \llg \frac{D}{P\eta^2}+\frac{D^2}{P\eta}.
\]
The dyadic sums cost logarithms. Restoring the original
parameters, the total apart from the small nonzero modes is
\begin{equation}\label{eq:fourcost}
   \llg \frac1{D\eta}+\frac{\eta}D+
               \frac{D^2}{P\eta}+\frac{D}{P\eta^2}.
\end{equation}
For $R\ge P$ the first and third terms equal $RP^{-4/3}$
and the last is its square. For $R\le P$ the second is
$\max(R^{-1/3},K/R^2)$, the first is no larger and the
last two are $\le R^{-1/3}$ by $D\le P^{1/3}\eta^{2/3}$.
This proves Proposition~\ref{prop:band}.\qed

\section{Long factors and divisor coefficients}\label{sec:hybrid}

We now return to general coefficients and the rectangle of
Section~\ref{sec:moment}. Write
\[
  U[c;P]=\frac1P\sum_{\N\afr\asymp P}
                c(\afr)\psi_k(\afr)(\N\afr)^{-it}.
\]
A product of a fixed number of normalized polynomials has
this form with the product length. We call the coefficients
divisor bounded if $|c(\afr)|\le L^{C_0}\tau_j(\afr)$
for fixed $C_0,j$. This convention is preserved by fixed
convolutions on fixed compact subintervals of the scaled
norm axis. In particular $\sum |c|^2\llg P$. All lengths,
heights and types here are at most a fixed power of $X$.

The usual second moment is
\begin{equation}\label{eq:divordinary}
    \sum_\cE |U[c;P]|^2\ll_\eps X^\eps(1+K/P)
\end{equation}
by \cite[Lemma 5.1]{Lines}. For bounded coefficients the
loss is only logarithmic. We can also use its bounded
coefficient version on elements with all integral angular
frequencies, by separating $k\bmod4$, adding associates
and absorbing the representative phase. It holds for a
sum-integral as well as a spaced sum. We first save a power
on a long \emph{smooth} factor, then use that gain to
remove $X^\eps$ for a long \emph{divisor bounded} factor.

\begin{lem}\label{lem:long}
For $P\ge X^{c_0}$ with fixed $c_0>0$ the smooth polynomial
of Section~\ref{sec:moment} satisfies
\begin{equation}\label{eq:long}
         \sum_\cE |U_P^\circ|^2\llg K/P+Q^2/P^2 .
\end{equation}
The same holds for the sum-integral, including the element
version with trivial finite part and all angular orders.
\end{lem}

\begin{proof}
Apply planar Poisson summation on every class modulo $q$.
The zero term was subtracted in \eqref{eq:origin}.
On $2+|k|+|t|\asymp R$ the nonzero dual points are negligible
when $R<c\sqrt P/q$ as in \eqref{eq:point}. Otherwise
restrict to $|h|\asymp qR/\sqrt P$ by integration by parts.
The errors can be made $O_D(X^{-D})$ in total, since
$R\gg X^{c_0/3}$ in the second range. The finite sum is
bounded by $q^2$, which cancels the lattice density, and
its normalized value depends only on $h$.

In the scaled plane change from $z$ to $y=z\sqrt P h/(qR)$.
Up to a common phase this extracts
$\ang{-k}(h)|h|^{2it}$. The phase in $y$ is
\[
          k\arg y-2t\log|y|-2\pi R\Re y .
\]
The holomorphic derivative of the function whose real
part is this phase is $(-2t-ik)/y-2\pi R$. Its only zero
is nondegenerate. On the fixed annulus the integral costs
$\llg R^{-1}$ by stationary phase, also after a fixed
number of derivatives in $|h|\sqrt P/(qR)$ since that
parameter now enters only the amplitude. Separate this
parameter on a compact interval with a smooth cutoff by a
Fourier series. Its coefficients may depend on $k,t$ but
are $\llg R^{-1}(1+|j|)^{-3}$ at index $j$. For each index
the remaining polynomial has bounded coefficients independent
of $k,t$, norm length $P'=q^2R^2/P$ and frequencies
$(-k,-t)$. By the bounded coefficient mean square the cost
is $\llg R^{-2} P'(K+P')$. Sum the dyadic bands to get
\eqref{eq:long}.
\end{proof}

\begin{lem}\label{lem:log}
For $P\ge K X^\delta$, $\delta>0$ fixed, and divisor bounded
coefficients,
\[
                 \sum_\cE |U[c;P]|^2\llg1 .
\]
The estimate holds also on translates and for sum-integrals.
\end{lem}

\begin{proof}
Absorb translations into the coefficients and use one
generator per ideal. Majorize the frequency cutoffs by
squared sinc functions with compactly supported transforms,
as in \cite[Lemma 5.1]{Lines}. For spaced heights first use
Sobolev on disjoint unit intervals after multiplying the
sum by $P^{it}$. The derivative only changes the coefficient
majorant by a constant. We are left with a bound by
\[
  \frac{O(K)}{P^2}\sum_{z,y}|c(z)c(y)|,\quad
       |\arg(y/z)|\ll 1/M,\quad |\log|y/z||\ll 1/T,
\]
with both norms comparable to $P$. Here we may sum over all
angular types after the choice of generators. By symmetry
replace the coefficient product by $|c(z)|^2$. The variable
$y$ is now free. Extend to all $y$ with a fixed smooth radial
majorant and majorize the two restrictions by smooth positive
bumps at the indicated scales, periodizing in angle.

Expand these bumps again. Their joint Fourier coefficients
are
\[
    \ll_D K^{-1}(1+|k|/M)^{-D}(1+|t|/T)^{-D}.
\]
This cancels the factor $K$ and we may restrict
$|k|\le M X^{\delta/4}$, $|t|\le T X^{\delta/4}$ with
arbitrary power accuracy. The two variables have opposite
frequencies. The zero dual term of Poisson on $y$ gives
$\ll P^{-1}\sum_z |c(z)|^2\llg1$, since it has $k=0$ and
rapid decay in height. On the remainder Cauchy costs
$\llg X^{-\delta/4}$ for the normalized free variable by
Lemma~\ref{lem:long} and $\ll_\eps X^\eps$ for the other
one by \eqref{eq:divordinary} applied to $|c|^2$. This
proves the lemma.
\end{proof}

In particular a smooth factor of length $P\ge KX^\delta$,
after subtraction of \eqref{eq:origin}, can be paired with
an arbitrary divisor bounded polynomial of length $X/P$.
For $K\le X^{1/2-\delta}$ the sum of absolute products is
small by a power of $X$. Indeed \eqref{eq:long} and
\eqref{eq:divordinary} give the bound
\begin{equation}\label{eq:longpair}
      \ll_\eps X^\eps(K/P+K^2/X)^{1/2}.
\end{equation}

\section{Large values and three groups}\label{sec:triples}

The next estimates explain the dependence on the two sides
of the frequency rectangle. We use $p=\log_X P$ for a length
exponent. The spectral type of Section~\ref{sec:spec} will no
longer occur.

\begin{lem}\label{lem:gram}
Suppose $Q\le X^a$ and $U=U[c;P]$ has divisor bounded
coefficients. On every subset $\cF$ of a spaced set,
\begin{equation}\label{eq:gram}
   \sum_{\cF}|U|^2\llg 1+|\cF|X^{-u},\qquad u=p/2-a/3.
\end{equation}
For $u>0$, $K\le X^b$ and $2\le d\le D$,
\begin{equation}\label{eq:large}
  \sum_\cE |U|^d\ll_\eps
      L^C\sup_\cE |U|^{d-2}
       +X^{(b-p)_+-(d-2)u/2+D\eps} .
\end{equation}
For any fixed $p\ge c_0>0$ and polynomial frequency ranges
one also has $\sum_\cF |U|^2\llg1$ when $|\cF|\le X^\eta$,
for some $\eta>0$ depending only on $c_0$ and the ranges.
\end{lem}

\begin{proof}
Absorb the finite character and one angular representative
modulo four into the coefficients. Take the Gram matrix of
the remaining characters against a smooth nonnegative norm
cutoff equal to one on the support. Its entries, divided by
$P$, have modulus
\[
  \ll X^{-u}+\ind_{k=k'}(1+|t-t'|)^{-2}
\]
by \cite[Lemma 4.1]{Lines} for the pair $(1/6,2/3)$ and
trivial finite part. The second term has bounded row sums.
Apply the row sum bound and duality, using
$P^{-1}\sum|c|^2\llg1$. On $|U|\ge X^{-u/2+\eps}$ the
cardinality term in \eqref{eq:gram} can be absorbed in
the left side, giving the first term of \eqref{eq:large}.
Use \eqref{eq:divordinary} below this threshold. The last
assertion is \cite[Lemma 5.2]{Lines}, proved by the same
argument with a sufficiently high iterate of the exponent
pair operation $A$.
\end{proof}

We will often isolate one factor of intermediate size. The
following counting statement allows that size to be merely
a power of $L$.

\begin{lem}\label{lem:rare}
Let $K\le X$, $U=U[c;P]$, $P\le X^{1/5}$ and
$|c|\le L^{C_0}$. For fixed $A,\eta>0$ one has
\begin{equation}\label{eq:rare}
        \#\{(k,t)\in\cE: |U|>L^{-A}\}\le X^\eta
\end{equation}
in either of the following situations.
\begin{enumerate}
\item $P\ge X^{c_0}$ for some fixed $c_0>0$.
\item $P\ge L^B/2$ and every prime ideal in the support
factorizations has norm at least $L^B$, with $B$ sufficiently
large in terms of $A,\eta,C_0$ and the fixed supports.
\end{enumerate}
\end{lem}

\begin{proof}
Take $h=\lceil L/\log P\rceil$ and use the second moment
of $U^h$. In the first case $h$ is bounded and
\eqref{eq:divordinary} gives $\ll_\eps X^\eps$ since
$P^h\ge X$. In the second case the unnormalized coefficients
are bounded by
\[
 L^{C_0h} h^{\,h\log(CP)/(B\log L)}
\]
for a fixed support constant $C$. Indeed each prime copy
has at most $h$ possible factors. The norm is at most
$(CP)^h$. Subdivide into $O(h+1)$ dyadic intervals, each
of length at most $(CP)^h$. On each, the bounded coefficient
estimate before normalization costs at most
$\llg (CP)^{2h}$ times the square of the displayed bound.
After division by $P^{2h}$ and multiplication by $L^{2Ah}$
this is $X^{O((A+C_0+1)/B)}$ up to logarithms, which suffices.
\end{proof}

\subsect{Allocating the three moments}
Fix $0<\delta<10^{-3}$, and write
\begin{equation}\label{eq:ab}
 \tfrac14\le a\le\tfrac13,\quad b=\tfrac5{12}-\tfrac a6,\qquad
           K\le X^{b-\delta},\quad Q\le X^{a+\gamma}.
\end{equation}
For the moment we permit a small $\gamma\ge0$ depending on
$\delta$. We have $13/36\le b\le3/8$.
Consider three divisor bounded polynomials $U_i$ with length
exponents $p_i\le b$ and $\sum p_i=1$. Suppose
$\sup_{\cE}|U_i|\ll X^{-\eta_0}$ for a fixed $\eta_0>0$
for each $i$. Then for some $\eta_1>0$
\begin{equation}\label{eq:triple}
                \sum_{\cE}|U_1U_2U_3|\ll X^{-\eta_1}.
\end{equation}
If each individual bound is instead $\ll_D L^{-D}$ for
every $D$, the conclusion holds with arbitrary logarithmic
saving.

To see the constraint on $b$, first take $p_i=1/3$. The
second term in \eqref{eq:large} with $d=3$ saves a power if
$b-1/3<(1/6-a/3)/2$ before allowing margins. The boundary
is precisely the line in \eqref{eq:ab}. For unequal lengths
put
\[
   u(p)=p/2-a/3,\qquad
   s(p)=\frac{u(p)}{2u(p)+2(b-p)} .
\]
On $1-2b\le p\le b$ we have $u(p)\ge1/72$, and $s$ is
increasing and convex, as is seen by differentiating the
linear fractional expression. Since $s(1/3)=1/3$, we get
$\sum_i s(p_i)\ge1$. Take the reciprocal H\"older exponents
$s(p_i)/\sum s(p_j)$. They are bounded below by an absolute
constant and at most $1/2$. For the corresponding moments
$d_i$, one has
\[
      b-p_i-(d_i-2)u(p_i)/2\le0 .
\]
If $p_i\le b-\delta$, replacing $b$ by $b-\delta$ and
$u$ by $u-\gamma/3$ makes this strict by at least
$\delta/2$ for sufficiently small $\gamma$. If
$p_i>b-\delta$, Lemma~\ref{lem:log} applies for
$p_i\ge b-\delta/2$ and the same strict saving in the
second term holds with a smaller margin below that point.
At least one $d_i$ is at least three, and on this moment
the individual bound saves the required amount in all cases.
The other moments cost at most powers of $L$. This proves
both claims, also for bounded perturbations of the lengths
by fixed multiplicative constants after reducing the margins.

\section{Four lengths near a quarter}\label{sec:shape}

When a product of length $X$ has four smooth factors it is
useful to bound each fourth moment by a power with exponent
linear in $p-1/4$. The linear terms then sum to zero. We
keep track of the gain off this central length, since at the
endpoint we will have to discard a small neighborhood of
four equal lengths.

\begin{lem}\label{lem:slope}
Use $a,b,\delta$ as in \eqref{eq:ab} and let
\[
 c=\frac{2a}{3(a+b-1/2)}=\frac{8a}{10a-1},\qquad
 e=\frac{b-c/4}{2-c},\qquad
 G(\gamma)=2\max(\gamma,0)+\tfrac12\min(\gamma,0).
\]
There are $\theta,\gamma_0>0$ depending only on $\delta$
such that, for $K\le X^{b-\delta}$, $Q\le X^{a+\gamma}$,
$|\gamma|\le\gamma_0$, and $e\le p=\log_X P\le b$,
\begin{equation}\label{eq:slope}
 \sum_\cE |U_P^\circ|^4\llg
            X^{c(1/4-p)-\theta|p-1/4|+G(\gamma)} .
\end{equation}
The parameters $\theta,\gamma_0$ can be reduced at will.
\end{lem}

\begin{proof}
We have $8/7\le c\le4/3$, $0.06\le e\le0.09$ and
$b-e>1/4$, by substitution. For $p\le1/4-\delta/100$
use \eqref{eq:divordinary} on the square, giving exponent
$\max(0,b-\delta-2p)+\eps$. The definition of $e$ gives
$b-2p\le c(1/4-p)$. The zero exponent also has fixed room.
The same is true of the fourth moment of $I_P$. This
proves the assertion in this range if $\eps,\theta,\gamma_0$
are sufficiently small in terms of $\delta$.

We may assume $p\ge1/4-\delta/100>0.249$. Split into
dyadic bands $R=X^r$ of the larger frequency, including a
bounded band at the bottom. For $R\le P$ use \eqref{eq:point}
and the ordinary second moment. The cost in the exponent is
\begin{equation}\label{eq:lowband}
        (b-\delta-p)_++2r/3-p
\end{equation}
up to logarithms. We show that this range, supplemented by
the second bound in \eqref{eq:band}, gives a fixed saving
over $c(1/4-p)$. When $p\ge b-\delta/2$, use $r\le a+\gamma$.
At $p=b$ the gap between $c(1/4-b)$ and $2a/3-b$ is
$(2-c)(b-a)/2$ and $b-a\ge1/36$. The gap increases as $p$
decreases.

For $p\le b-\delta/2$ set
\[
        r_0=\tfrac32\big(1/2-b+(2-c)(p-1/4)\big).
\]
Up to $r_0+\delta/4$ use \eqref{eq:lowband} and
$(b-\delta-p)_+\le b-p-\delta/2$. Above this point
$r>0.18$, $K\le R^2$ since $b\le3/8$, and $r_0<a$ if
$\gamma_0<\delta/4$. Use the second line of \eqref{eq:band}.
Its two exponents suffice because
\[
 b-2r_0=4b-3/2-3(2-c)(p-1/4)
                \le c(1/4-p)+3\delta/100,\qquad
                 r_0/3\ge c(p-1/4).
\]
For the last inequality the two sides agree at $p=(a+b)/2$,
where $r_0=a$, and the left side has smaller slope.
The subtracted integral is negligible in these large bands.
This proves the fixed saving for $R\le P$.

For $R>P$, $K\le P^{5/3}$. Lemma~\ref{lem:log} on the
square gives $\llg1$. Below $P^{4/3}L^{-10}$ use also
the first line of \eqref{eq:band}. Thus throughout $R>P$
we have, up to logarithms, exponent
\begin{equation}\label{eq:highband}
            \min(0,a-1/3+\gamma+\tfrac43(1/4-p)).
\end{equation}
Indeed when the cutoff is exceeded the second entry is
at least $-10(\log L)/L$. For $p\le1/4$ and $\gamma\ge0$
zero suffices. For $p\le1/4$ and $\gamma<0$ take the mean
of the two entries, using $c-\theta>2/3$. For $p\ge1/4$
use the second entry. If $a\le7/24$ the gap $1/3-a$ absorbs
$\theta|p-1/4|$, and for $a\ge7/24$ we have $4/3-c$
bounded below by a positive constant. Choosing the two small
constants to fit the preceding fixed savings proves
\eqref{eq:slope}.
\end{proof}
\begin{prop}\label{prop:family}
Take smooth polynomials with $P_i=X^{x_i}$,
$x_i\ge0.054$ and $\sum x_i=1$. Suppose
$K\le X^{b-\delta}$, $Q\le X^{a+\gamma}$, $|\gamma|\le
\gamma_0$ as above. The sum over $\cE$ of the absolute
product of the $U_{P_i}^\circ$ is $\ll X^{-\eta}$ for some
fixed $\eta>0$ depending on $\delta$, with one possible
exception. For four factors we allow the additional bound
\begin{equation}\label{eq:exception4}
              \llg X^{G(\gamma)-(\theta/4)\sum_i|x_i-1/4|}.
\end{equation}
Here and below $\gamma_0$ may have to be reduced.
\end{prop}

\begin{proof}
Each individual factor saves a fixed power. In fact
$A^{12}B(0,1)$ in the notation of \cite[(4.2)]{Lines}
gives a saving with sign determined by $14x_i-2(a+\gamma)>0$,
as in \eqref{eq:point} after subtracting the dual origin.
We specify how to apply ordinary polynomial estimates to
products of centered factors. On the points where some
$|I_{P_i}|>X^{-2}$ we have $k=0$ and $|t|\le X^{0.01}$
for large $X$, by rapid decay. There each centered factor
is negligible to any fixed power by Poisson. Elsewhere we
may replace any centered factor by the corresponding
uncentered one at total cost $\llg K X^{-2}$, and it
retains an individual power saving. This convention also
permits the use of \eqref{eq:longpair} if some $x_i\ge b$.
Assume henceforth $x_1\le\cdots\le x_h<b$.

We may finish if two disjoint groups have sums at least $b$
and there is one more factor. Apply Cauchy, Lemma~\ref{lem:log}
and the individual saving. We may also finish if exactly
one factor remains after forming two groups each of sum at
most $b$. With the remaining factor estimated by
\eqref{eq:point}, the exponent from \eqref{eq:divordinary}
and Cauchy is at most
\[
        b+(a+\gamma)/3-1/2+\eps<0 ,
\]
since $b+a/3-1/2\le-1/36$. Finally any partition into three
groups each of sum at most $b$ works by \eqref{eq:triple}.

There are at least three lengths. The case $h=3$ follows,
as does $h=4$ with $x_1+x_2\le b$. If $h=4$ and $x_1\ge e$,
apply Lemma~\ref{lem:slope} and H\"older directly, giving
\eqref{eq:exception4}. If $x_1<e$ and $x_1+x_2>b$ then all
three others exceed $b-e>1/4$. For each of them Cauchy
between second and fourth moments bounds the sum of cubes
by a quantity of exponent at most
\[
       \tfrac12\big(b+c/4-(1+c)x_i\big)+O(\gamma_0+\eps).
\]
The three exponents have strictly negative sum since
\[
  1-e-\frac{3(b+c/4)}{1+c}
       =\frac{(10a-1)(108a^2-68a+11)}
                    {24(6a-1)(18a-1)}>0.
\]
The quadratic has discriminant $-128$. Use H\"older and
bound the first factor trivially.

\subsect{Five or more lengths}
Remove $r=x_1$, write $R=1-r$ and $G_1=R-2b>0$. We may
suppose no subset of the remaining lengths sums into
$[b,R-b]$, by the first grouping above. Call lengths among
these $h-1$ large if they exceed $G_1$ and small otherwise.
Adding an unused small length to a sum below $b$ leaves
it below $b$, by the excluded interval. Thus each large
length together with all the small ones sums to less than
$b$. There must be at least three large lengths. Each is
at least $r$ and greater than $G_1$, hence greater than
$(1-2b)/2\ge b/3$. Thus there are at most five, since
two disjoint triples would suffice.

With three large lengths at least one small length remains.
Put all small ones with one large length and $r$ with
another. Each such group has sum below $b$, leaving a
single factor. With four or five large lengths there is a
pair of them of sum below $b$ or two disjoint pairs would
suffice. The sum of the small lengths is then
\[
          <b-2\max(r,1-2b-r)\le r.
\]
The second inequality follows by splitting at $r=(1-2b)/2$
and using $b\le3/8$. Thus there are no small lengths.
With five large lengths every pair sums to less than $b$
since its complementary triple exceeds $b$. Reinsert $r$
and use three pairs. With four, let them be $u\le v\le w\le y$.
Then $u+v<b$, so $w+y>R-b$, and
\[
    u+y\ge\max(r,1-2b-r)+(R-b)/2\ge3/4-b\ge b.
\]
Consequently $v+w<b$ or we are done already. The three
groups $(r,u),(v,w),(y)$ suffice. This proves the proposition.
\end{proof}

\section{The mean theorem for Gaussian ideals}\label{sec:prod}

Let $\Lamb$ and $\mub$ denote the von Mangoldt and M\"obius
functions of ideals. Thus $\Lamb(\pfr^j)=\log\N\pfr$ for
$j\ge1$. The principal character condition below includes
$k=0$.

\begin{thm}\label{th:mean}
Fix $A,\delta>0$ and $q\le L^{C_0}$. Suppose
\begin{equation}\label{eq:rectangle}
 Q\le X^{1/3-\delta},\qquad K\le X^{3/8-\delta},\qquad
                      KQ^{1/6}\le X^{5/12-\delta}.
\end{equation}
For $F=\Lamb$ or $\mub$ and a fixed smooth weight $W$
of compact support in $(0,\infty)$ put
\[
  S_F(k,t)=X^{-1}\sum_\afr F(\afr)\psi_k(\afr)
                 (\N\afr/X)^{-it} W(\N\afr/X).
\]
On every spaced set in the rectangle, and also for the
sum-integral, we have
\begin{equation}\label{eq:mean}
 \sum_\cE\left|S_F(k,t)-
    \ind_{F=\Lamb,\,\psi_k\ {\rm principal}}
           \int_0^\infty W(y)y^{-it}\dd y\right|\ll_{A,\delta} L^{-A}.
\end{equation}
The implied constant also depends on the fixed supports,
weight and modulus exponent.
\end{thm}

\subsect{Exceptional frequencies of a single factor}
We record the product argument in a form that also works
later with weights detecting the least prime factor.
In a product of at most $100$ normalized polynomials call a
factor smooth when it has the form of Section~\ref{sec:moment}
with a fixed dyadic weight, possibly times $\log\N$.
At the principal character use only $|t|\ge L^4$.
For any smooth factor the sum of the subtracted terms
$|I_P|$ on this domain is $O_D(L^{-D})$ for each $D$ by
integration by parts, even with the logarithm. Thus in
absolute products we can remove all such terms first,
estimating other factors trivially by $\llg1$. At a
nonprincipal character they vanish exactly. All applications
of smooth bounds below use this convention. In particular
a smooth factor of length $\ge X^{c_0}$ for fixed $c_0>0$
has an arbitrary logarithmic saving individually, by
\cite[Lemma 4.1 and (4.2)]{Lines}, with $j$ sufficiently
large in $A^jB(0,1)$.

\begin{lem}\label{lem:isolate}
Assume \eqref{eq:ab} with $\gamma$ sufficiently small in
terms of $\delta$. Isolate one factor as in
Lemma~\ref{lem:rare}, and suppose the remaining product has
length in $[X^{0.9447},X^{1.01}]$. Its factors are divisor
bounded, and those of length exceeding $X^{0.0555}$ are
smooth. Suppose also that each remaining factor of length
at least $X^{c_0}$, for a sufficiently small fixed
$c_0\le10^{-4}$, is individually $\ll_D L^{-D}$ for all
$D$ on the domain just specified. Then the sum over $\cE$
of the absolute product including the isolated factor is
$\ll_D L^{-D}$ for any prescribed $D$. In the second case
of Lemma~\ref{lem:rare} choose $B$ sufficiently large in
terms of the desired accuracy and fixed parameters.
\end{lem}

\begin{proof}
Off the exceptional set in \eqref{eq:rare} form a group
of remaining factors up to the first crossing of $X^b$.
If the rest also reaches $X^b$, Cauchy and
Lemma~\ref{lem:log} cost only logarithms. Choose $A$ in
\eqref{eq:rare} larger than these losses plus $D$.
Otherwise the factor at the crossing has length exponent
at least $0.9447-2b>0.0555$, so is smooth. Estimate it
by \eqref{eq:point} and the two groups on either side by
Cauchy and \eqref{eq:divordinary}. The cost in the exponent
is at most
\[
  b+(a+\gamma)/3-0.9447/2+\eps<0,
\]
since $2b+2a/3\le17/18$. An empty group is allowed.

On the exceptional set a remaining length $\ge X^{0.43}$
saves a fixed power individually by \eqref{eq:point}.
Otherwise at least three remaining factors have length
$\ge X^{c_0}$ by the total length and their number.
Use the sparse assertion of Lemma~\ref{lem:gram} on two
and the individual estimate on a third. Choose $\eta$ in
Lemma~\ref{lem:rare} small enough for both arguments.
All losses on this set are logarithmic.
\end{proof}

\subsect{Applying the convolution identity}
Write $\delta_1$ for the identity of convolution on ideals.
Let $g$ be either the constant one function or the indicator
of ideals with no prime factor of norm below $Z$, including
the unit. With $h=40$ and a fixed $C$ sufficiently large put
\[
  m_0=\mub g\ind_{\N\le(CX)^{1/h}}.
\]
At norms at most $CX$ we have
\begin{equation}\label{eq:hb}
   \mub g=\sum_{j=1}^h (-1)^{j-1}\binom hj
                    m_0^{*j}*g^{*(j-1)} .
\end{equation}
Indeed $\mub g$ is the convolution inverse of $g$, and
$(\delta_1-m_0*g)^{*h}$ vanishes in this range. Multiply
$\delta_1-(\delta_1-m_0*g)^{*h}$ by this inverse under
convolution. Convolving \eqref{eq:hb} with $g\log\N$
gives $\Lamb g$. This is Heath-Brown's identity
\cite{HBid} on the allowed ideals.

\begin{proof}[Proof of Theorem~\ref{th:mean}]
It suffices to treat the spaced version by choosing maxima
on unit intervals and splitting them by parity, with a
constant enlargement of the rectangle. Take
$a=\max(1/4,\log_X Q+\delta/2)$ and $b=5/12-a/6$.
After reducing $\delta$ we have $Q\le X^{a-\delta}$ and
$K\le X^{b-\delta}$. By \cite[Lemma 6.1]{Lines}, the
individual estimate from the zero-free region for Hecke
functions, the principal character at $|t|\le L^5$ has
the required error, with arbitrary logarithmic accuracy.
The main term at larger heights is negligible in sum by
integration by parts.

Apply \eqref{eq:hb} with $g=1$ and smooth dyadic partitions.
There are at most $80$ variables, and in each of $O(L^C)$
boxes the product of lengths is $\asymp X$. Separate $W$ by
Mellin inversion, shifting the common height by $v$.
The range $|v|>X^{\eps_0}$ is negligible by rapid decay for
any fixed $\eps_0>0$. Take $\eps_0$ small enough to preserve
half the margins. The extra region on the principal type
with shifted height $\le L^4$ in modulus forces $|v|>L^2$
and costs only a power of $L$ before the rapidly decreasing
Mellin weight, by spacing and trivial bounds. Thus it
suffices to prove arbitrary logarithmic saving for each
absolute product on the specified domain.

If one length is between $X^{c_0}$ and $X^{0.055}$, isolate
it by Lemma~\ref{lem:isolate}. The remaining nonsmooth factors
are dyadic parts of $m_0$, of lengths $\ll X^{1/40}$.
Their individual estimate at length $\ge X^{c_0}$ is
\cite[Lemma 6.1]{Lines} for $\mub$, which allows the sharp
upper cutoff. Otherwise bound the lengths below $X^{c_0}$
trivially by logarithms and replace $X$ by the product $X'$
of the remaining lengths. Taking $c_0$ small in terms of
$\delta$ preserves a fixed margin on both $K$ and $Q$
in this base. All remaining factors are smooth with
$\log_{X'} P_i\ge0.054$. Use Proposition~\ref{prop:family}
with a fixed negative $\gamma$ of sufficiently small
modulus. Even \eqref{eq:exception4} then saves a power.
This proves \eqref{eq:mean}.
\end{proof}

\section{Returning to the plane}\label{sec:sect}

We give the passage from mean estimates to the three regions
used below. For an annular sector take
\[
  \cR=\{z:X<|z|^2\le X+Y,\ \arg z\in I\},\qquad V=Y|I|.
\]
For a rectangle take $X=N^2$, $N<\Re z\le2N$,
$0<\Im z\le H\le N$ and $V=NH$. We also use a strip
with weight $W(|z|^2/X)G(\Im z/H)$, where the factors have
fixed compact supports away from zero in the first variable,
and $V=NH$. Throughout, area refers to planar Lebesgue
measure. The area of the sector is $V/2$.

\subsect{Smooth tests}
We use smooth cutoffs $\Phi$ in these regions. For indicators
smooth at relative scale $L^{-C}$ in each of the defining
intervals. The change concerns $O(VL^{-C}+\sqrt X)$
lattice points, by the area estimate with the boundary
covered by unit squares. For later use, if $V\ge X^{11/18}$,
\begin{equation}\label{eq:divplane}
      \sum_{z\in\cR\cap\OO}\tau_j((z))^h\llg V
\end{equation}
for fixed $j,h$, and likewise for the other regions, with
fixed enlargements in each case and $|z|^2\asymp X$. Indeed
each ideal of norm $d$ contributes
\begin{equation}\label{eq:lattice}
  \frac{\operatorname{area}(\cR)}d+O(1+\sqrt{X/d})
\end{equation}
by the same argument after a rotation and dilation.
This is $O(V/d)$ for $d\le X^{0.1}$. In the prime ideal
factorization of $(z)$ there are boundedly many factors
of norm $>X^{0.05}$. Group the others until the product
first exceeds $X^{0.05}$ and repeat, keeping any last
incomplete group. There are boundedly many groups, of
norms $\le X^{0.1}$. By submultiplicativity the divisor
power is bounded by a constant times the sum over such
divisors of a fixed larger power of $\tau_j$. Apply
\eqref{eq:lattice} and the harmonic divisor sum. Thus the
cost of smoothing also for divisor bounded weights is
$\ll_D V L^{-D}$ by Cauchy if $C$ is sufficiently large.

In angle and $\log(|z|^2/X)$ use Fourier inversion in
$e^{ik\arg z}(|z|^2/X)^{-it}$. Each coefficient is
$O(V/X)$ for bounded cutoffs. The two basic frequency scales
are
\begin{equation}\label{eq:geom}
 (M_0,T_0)=
  \begin{cases}
     (\max(1,1/|I|), X/Y)&\text{for the sector},\\
     (N/H,1)&\text{for the rectangle or strip}.
  \end{cases}
\end{equation}
For the latter two supports the angular measure at any
radius is $O(H/N)$ and a normalized radial derivative of
$\Im z/H$ stays bounded on the support. Angular derivatives
cost $O(N/H)$ each, besides powers of $L$. This proves
rapid decrease at the indicated scales up to such powers.

At the endpoint we require truncation at $M=M_0 L^{C_1}$,
$T=T_0 L^{C_1}$ with a negligible tail even after a fixed
power loss in $X$. Choose cutoffs by convolution with the
bumps used in \eqref{eq:gevrey}. On the support the derivatives
of order $j$ in either coordinate are bounded by
$(C_2 L^{C_2} M_0)^j(j!)^2$ or $(C_2 L^{C_2} T_0)^j(j!)^2$,
times a fixed initial bound. For the rectangle and strip
this follows by the chain rule, since derivatives of positive
order of the inner analytic functions in each coordinate
are bounded by $C_3^{j+1}j!$ times the corresponding scale.
Integrating by parts in the coordinate with larger scaled
frequency, as in \eqref{eq:gevrey}, proves the assertion
for sufficiently large fixed $C_1$. We allow extra fixed
powers of $L$ in the bounds when the cutoff is multiplied
by a polynomial of fixed degree and logarithmic height on
the scaled support.

\subsect{The interior of the range}
We prove the first sector assertion of Theorem~\ref{th:sector}.
For $F=\Lamb,\mub$ insert a fixed smooth norm cutoff equal
to one on the support. Summing over the four associates
keeps precisely $4\mid k$ with a factor four. The assumptions
give \eqref{eq:rectangle} with a smaller margin since
$M_0T_0\asymp X/V$. Use Theorem~\ref{th:mean} at $q=1$
and the coefficient bound $O(V/X)$. The only main term,
for $\Lamb$, is four times the integral in norm of the
angular average, hence
\[
                         \frac4\pi\int_\C\Phi(z)\dd z .
\]
This gives $2V/\pi$ up to the stated error. Replacing the
ideal weight by $\Lambda(|z|^2)$ or the log prime weight
costs $O(\sqrt X L^3)$, by the count of prime powers and
their representations.

For the signs, with either primitivity convention, put
\[
  a((z))=f(|z|^2)P(\Re z,\Im z),\qquad
                  \nu=a*\mathbf1,\quad a=\nu*\mub .
\]
We have
\begin{equation}\label{eq:nu}
  |\nu|\le\tau_2,\qquad
         \sum_{\N\afr\le C X}\frac{|\nu(\afr)|}{\sqrt{\N\afr}}
                                                  \llg1 .
\end{equation}
In the Euler product grouped by rational prime the linear
terms vanish and the coefficient in degree $j\ge2$ costs
$O((j+1)^2)$. This uses the two split ideals together
when testing primitivity. Mertens' estimate proves
\eqref{eq:nu}, as in \cite[Section 9]{Lines}. The terms
$\N\afr>L^D$ in the convolution cost
$\llg V L^{-D/2}+\sqrt X$ by \eqref{eq:lattice}.
For each smaller $\afr$ apply the result for $\mub$
to the rotated sector at the divided norm scale, with a
smaller margin and increased accuracy. This proves the
interior assertion for the signs.

\subsect{A smooth count with a divisor weight}
We will use the following consequence separately at the
endpoint. Suppose $K=MT\le X^{1/2-\delta}$ after truncation
and $D\le X^{1-\delta}/K$. For arbitrary divisor bounded
$c$ supported on $\N\afr\asymp D$ one has, for some
$\eta>0$ depending on $\delta$,
\begin{equation}\label{eq:divtest}
 \sum_{z\ne0}\Phi(z)\sum_{\afr\mid(z)}c(\afr)
   =\int_\C\Phi(z)\dd z\sum_\afr\frac{c(\afr)}{\N\afr}
                                      +O(VX^{-\eta}).
\end{equation}
Indeed, use the Fourier expansion above and insert a fixed
smooth norm cutoff on the free cofactor of length $X/D$.
For its centered part use \eqref{eq:longpair} with
$P=X/D$, multiplying the normalized bound by $O(V)$.
The zero term \eqref{eq:origin} on that cofactor is exactly
its planar integral after summing the four associates.
For a fixed divisor a change of variable gives the indicated
density. This proves \eqref{eq:divtest} including the
frequencies of type zero.

\section{The signed sum in a thinner region}\label{sec:thin}

We prove Theorem~\ref{th:thin}. Here a sieve error of
relative size $(\log L)/L$ is acceptable. In exchange we
can supply an extra factor of short length. The remaining
product then needs only a logarithmic upper bound in mean.
We give details because the estimate is for one sector or
one rectangle, with no averaging of the region.

\subsect{Supplying a factor}
Put $\ell=\log L$, choose $\sigma>0$ small in terms of the
area margin and take $Z=L^B$, with $B$ large. Use lists
$\cP_j$, $j\ge0$, of prime ideals of rational prime norm
at least $Z$ in the intervals
\[
            (X^{\sigma/(8\cdot 2^{j+1})},
                       X^{\sigma/(8\cdot 2^j)}].
\]
Let $\xi$ equal $-1$ on all nonempty squarefree products
with at most $r_j=2(j+1)$ factors from each list, using
no other primes, and zero elsewhere. Its support is in
$[Z,X^\sigma]$ in norm since $\sum r_j2^{-j}=8$.
As in \cite[Section 17]{Lines}, this single negative sign
is used for every nonempty product. In either region
\begin{equation}\label{eq:supply}
   \sum_{z\in\cR\cap\OO}|a((z))-(\xi*a)((z))|
                                  \ll_\delta V\ell/L.
\end{equation}

Indeed the points whose norm is divisible by $p^2$ for a
rational prime on the lists are covered by three ideals of
norm $p^2$ for each such $p$. Their number is $\ll V/Z$
by \eqref{eq:lattice} for small $\sigma$, so their cost is
acceptable by \eqref{eq:divplane} and Cauchy. Elsewhere
removing a product changes the sign by $(-1)$ for each
removed prime and preserves the squarefreeness and
primitivity tests. If $l_j$ counts the prime ideals on
list $j$ dividing $(z)$, the error is bounded by
\[
       \prod_j \sum_{i=0}^{r_j}(-1)^i\binom{l_j}i .
\]
Each factor is nonnegative. Restore all points and expand.
The total lattice error by \eqref{eq:lattice} is
$O(X^{1/2+\sigma/2}+X^\sigma)$ by summing over ideals of
norm up to $X^\sigma$. The main term divided by area is
the expectation for independent prime ideal divisibilities
of probabilities $1/\N\pfr$. In particular both split
ideals may divide a point. The sum of probabilities on
each list is bounded by an absolute $C$, by Mertens'
theorem modulo four. By Bonferroni the expectation on that
list differs from the product of the complementary
probabilities by at most $C^{r_j+1}/(r_j+1)!$. Each such
product is bounded below, so the relative losses multiply
to a bounded factor. The product over all lists is
$\ll_\sigma(\log Z)/L$, proving \eqref{eq:supply}.

\subsect{A product with one extra variable}
Smooth the region as in Section~\ref{sec:sect} and expand
$\xi*a=\xi*\nu*\mub$. Truncate $\nu$ at $L^{C_0}$ with
arbitrary logarithmic accuracy. To justify this before
Fourier inversion, the number of points divisible by any
larger ideal in the support of $\nu$ is
$\llg V L^{-C_0/2}+\sqrt X$ by \eqref{eq:lattice} and
\eqref{eq:nu}. The absolute convolution is bounded by a
fixed divisor function. Apply Cauchy and \eqref{eq:divplane}.
The power of the logarithm in this argument is independent
of $B,C_0$.

Split the two extracted variables dyadically, at lengths
$D$ for $\xi$ and $D_0$ for $\nu$. Insert a fixed smooth
cutoff on the $\mub$ variable at length $P=X/(D D_0)$,
equal to one wherever the product is tested. The frequency
product after \eqref{eq:geom} satisfies
$K\le X^{7/18-\delta/2}$ after reducing the given margin
if necessary. At $k=0$, $|t|\le L^5$ use the individual
bound of \cite[Lemma 6.1]{Lines} on $\mub$. At other
frequencies use \eqref{eq:hb} with $g=1$ on this variable,
separating the cutoff by Mellin inversion as in
Theorem~\ref{th:mean}. Small shifted heights on the principal
type are disposed of there. The $\xi$ factor is evaluated
at the original height, or equivalently given a fixed
multiplicative phase for each Mellin shift. This does
not affect Lemma~\ref{lem:rare}. The truncated $\nu$
factor costs logarithms trivially.

On the set where the normalized $\xi$ factor exceeds
$L^{-A_1}$ in modulus, Lemma~\ref{lem:rare} gives at most
$X^\eta$ points for any fixed $\eta>0$ by choosing $B$
sufficiently large. The proof for the exceptional set in
Lemma~\ref{lem:isolate} applies unchanged. A length
$\ge X^{0.43}$ is smooth and saves a power even for
$Q\le X^{7/18}$ by \eqref{eq:point}. Otherwise the
remaining product has length $\gg X^{1-2\sigma}$ and
contains at least three lengths above $X^{c_0}$. Two
sparse mean squares and one individual estimate give
arbitrary logarithmic saving.

\subsect{Why the number $11/18$ occurs}
Outside that set take as base $X'$ the product of the
lengths from \eqref{eq:hb}. We have $X'\asymp P$.
With $\sigma$ and the truncation exponent in the Mellin
shift sufficiently small we may fix $b$ just below $7/18$
so that $K\le (X')^{b-\eta_0}$ for some fixed $\eta_0>0$,
also after the shift. We need only a logarithmic bound on
the mean absolute product of these factors, since $A_1$
can be chosen larger than all the losses. The exponents
in these losses are independent of $B$.

Write the length exponents in base $X'$. A length with
exponent at least $b$ is smooth and gives
\eqref{eq:longpair}. If a subset sums into $[b,1-b]$,
two applications of Lemma~\ref{lem:log} and Cauchy suffice.
Otherwise there are exactly three lengths above $1-2b$.
Indeed each length together with all unused lengths at most
$1-2b$ stays below $b$, since adding one of these cannot
jump across the excluded interval. Hence at least three
large ones are necessary. Any two large ones sum to more
than $b$ since $b<2/5$, so four would give two disjoint
groups of size at least $b$.

Write $x_1\le x_2\le x_3$ for the three large exponents
and $s$ for the sum of the others. All three are smooth.
Apply Theorem~\ref{th:fourth} to the two smaller ones,
enlarging the frequency product to $(X')^b$, and use
\eqref{eq:divordinary} on the third together with all the
small lengths. The latter group has exponent $x_3+s<b$.
With H\"older exponents $4,4,2$ the cost in powers of $X'$,
apart from an arbitrarily small loss, is
\[
 \frac{b-4x_1/3}{4}+\frac{b-4x_2/3}{4}
        +\frac{b-x_3-s}{2}
     = b-\frac13-\frac{x_3+s}{6}
     \le b-\frac7{18}<0 .
\]
The inequality uses $x_3+s\ge1/3$ and explains the choice
of which two lengths carry fourth moments. This finishes
the estimate of $\xi*a$ with arbitrary logarithmic saving.
The remaining error is \eqref{eq:supply}. Since $V=NH$
and $X=N^2$ for the rectangle, the required area follows
from $H\ge N^{2/9+\delta}$ with a change of margin. This
proves Theorem~\ref{th:thin}.\qed

\section{Two tests of the same line weight}\label{sec:proj}

We now turn to the absolute errors of Theorem~\ref{th:lines}.
Write $X=N^2$, $L=\log X$, $\ell=\log L$ and work first in
the range
\begin{equation}\label{eq:central}
 N^{0.32}\le H\le N^{0.4},\qquad
 d=\log^+(N/H^3),\quad \rho=(\ell+d)/L,\quad
 \Xi=\ell^2/\log\ell .
\end{equation}
We may assume $\rho$ smaller than a sufficiently small fixed
constant depending on the precision. The other cases are
treated in Section~\ref{sec:finish}. Let $F$ stand for
$\Lamb$ or $a$, and put $\iota=1$ for $\Lamb$ and $\iota=0$
for $a$. The weight $W(|z|^2/X)$ is bounded by one, supported
in $1/2\le |z|^2/X\le6$ and smoothed as in
Section~\ref{sec:sect}. The constants in the derivative
bounds are fixed in advance.

\subsect{Separating the line weight}
For $|u_m|\le1$ on $1\le m\le H$ use the decomposition
\[
           u_m=p_m+b_m,\qquad T_*=L^{D_0},
                  \qquad Y_*=(N/H)L^{D_1}.
\]
Divide $[1,H]$ into $\lceil T_*^6\rceil$ consecutive blocks
of comparable size. On each block $p$ is the orthogonal
projection onto the span of the exponentials
$\ei(jm/q)$ of distinct reduced frequencies modulo one
with $q\le T_*$, including zero. Extend all weights by
zero elsewhere. The coefficients in this basis are $O(1)$
and
\begin{equation}\label{eq:projnorm}
    \sum |b_m|^2\le H,\qquad \norm{p}_\infty+\norm{b}_\infty
                                  \ll T_*^2 .
\end{equation}
Indeed after normalization the Gram matrix has diagonal
one and off-diagonal row sums $O(T_*^{10}/H)=o(1)$ by
spacing, as in \cite[Lemma 10.1]{Lines}. The residual $b$
annihilates every function of period at most $T_*$ on
each block.

\begin{lem}\label{lem:group}
For any fixed accuracy $A$, choose $D_0$ large enough and
then $D_1$ large enough. Consider products of a fixed
number of Gaussian ideals in dyadic norm ranges of product
length $\asymp X$, with separate divisor bounded coefficients.
Sum over the four generators $z$ of their product with
weight $b_{\Im z} W(|z|^2/X)$. The sum is $O_A(NH L^{-A})$
if either
\begin{enumerate}
\item the factors split into two groups with products of
lengths $\gg Y_*$ each, or
\item one factor is free with length $\gg Y_*$, carrying
only a smooth dyadic weight with fixed order derivatives
bounded by fixed powers of $L$.
\end{enumerate}
The choices may accommodate a fixed power of $L$ in the number
of terms and the costs of separations, with these powers
specified before $D_0,D_1$.
\end{lem}

\begin{proof}
This is the argument of \cite[Lemma 16.1]{Lines}.
We recall the estimates to identify the uniformity in the
coefficients. Summing over the generators of each factor
separately requires division by $4^{s-1}$ for $s$ factors.
In the first case separate $W$ by Mellin inversion and let
the shorter group have length $R\ll N$. In the second
case let $R\ll NH L^{-D_1}$ be the length complementary
to the free factor. Bound grouped coefficients by divisor
functions. Truncate them, except for the free variable,
at $L^E$ and restrict the content $g$ of the generator of
the group of length $R$ to $g\le L^{E'}$. These restrictions
cost arbitrary logarithmic savings with $E,E'$ large,
independently of $D_0,D_1$. For the first use
\[
       \sum_{|n|\le 4N}\tau_j((n+im))^h\llg N
                       \quad(1\le m\le H)
\]
from \cite[Lemma 15.1]{Lines}, the divisor majorant for
all factorizations and \eqref{eq:projnorm}. For the second,
$g\mid n,m$ and the union of discarded points has size
$O(NH L^{-E'})$. Use H\"older with exponents $2,4,4$
on $b$, the divisor majorant and this indicator.

Divide the generator by $g$ and use the new parameters
$N'=N/g$, $H'=H/g$, $R'=R/g^2$, $b'_j=b_{gj}/g$.
Put $Q_*=T_*^{3/4}$, taking $D_0>4E'+10$. Then
$\sum|b'_j|^2\le H'$, $\norm{b'}_\infty\ll Q_*^3$,
and for $q\le Q_*$, $|v|\le Q_*^2$,
\[
   \left|\sum_j b'_j\ei(hj/q+vj/H')\right|
       \ll H' |v|/T_*^6\ll H' Q_*^{-3}.
\]
Insert the indicator of multiples of $g$ and subtract the
value of the slow exponential at one point of each block,
using $gq\le T_*$. Thus the hypotheses of
\cite[Proposition 10.2 and Lemma 13.1]{Lines} hold,
including $H'\ge Q_*^{10}$. After normalization by $N'H'$
their respective costs for bounded coefficients are
\[
    \ll (g^2 L^{-D_1}+L^{C_2}Q_*^{-1/32})^{1/2},
       \qquad
    \ll Q_*^{-2}+Q_*^3 L^{2-D_1/2},
\]
apart from fixed weight seminorms. Here $N'/(R'H')\ll
g^2 L^{-D_1}$ in the first case, and $R'\ll N'H'L^{-D_1}$
in the second. Constant factors at the endpoints of lengths
are absorbed by the dyadic supports. Restoring the truncated
coefficients costs fixed powers of $L$, and $gN'H'=NH/g$.
This permits the stated order of choices.
\end{proof}

\subsect{The terms to be subtracted}
The two weights $b$ and $p$ require different expansions of
$F$. We describe here the two corrections $R_3$ and $R_4$
that will occur. All partitions are fixed once, common to
all line weights and all tests of the given accuracy. Take
nonnegative smooth dyadic partitions of unity in norm with
bounded overlap, separating the unit ideal when needed.
The correction $R_j$ has the form
\begin{equation}\label{eq:Rj}
                R_j(\afr)=\sum_{E\mathfrak d=\afr}
                                  R_{j,E}(\mathfrak d).
\end{equation}
Here $E$ is a small cofactor and $\mathfrak d$ is a product
of $j$ prime ideals. The coefficients are bounded by
$O(L^\iota)$ times a fixed ideal divisor function, also
after summing the absolute contributions at a given ideal.
We use the following two descriptions, with the exact selections
made in Sections~\ref{sec:res} and \ref{sec:reserve}.
\begin{itemize}
\item For $R_3$ we have $E=(1)$ for primes, while for
signs $E$ consists of small prime factors. The three
prime lengths $P_i$ and cofactor length $D$ satisfy $P_iD<Y_*$ for all $i$. Thus
$D\ll\sqrt{Y_*^3/X}$ and $X/Y_*^2\ll P_i\ll Y_*$.
\item For $R_4$ we will use $\Delta$ in place of $E$ in
\eqref{eq:Rj}. Even for primes it includes four possible
small divisors resulting from a further expansion. We have
$\N\Delta\le\exp(O(\Xi))$. All its prime ideal factors
have norms $<L^B$ for a fixed $B$. Each of the four other
prime ideals has norm between $X^{0.249}$ and $X^{0.251}$,
with much finer restrictions in Section~\ref{sec:reserve}.
\end{itemize}
Both corrections are invariant under conjugation. When
$H^3/N\ge\exp(C_A\Xi)$ for sufficiently large $C_A$,
both will be empty.

The key is to test $F-R_3-R_4$ against \emph{both} parts
of the projection. Against $b$ we estimate $F-R_3$ by
Lemma~\ref{lem:group} and $R_4$ by grouping two pairs.
Against $p$ the roles are reversed. This leaves the actual
corrections to be bounded against the original weight $u$.
Bounding them separately against the many components of $p$
would multiply the error by a large power of $L$.

\section{The local factor after division by an ideal}\label{sec:dens}

On dividing $n+im$ by a cofactor $E$ the quotient runs on
a translated and rotated line. We compute its local density
in a way that permits a sum over $E$, even for exceptional
values of $m$.

For a rational prime $l$ let $d_l(E,m)$ be the probability
for uniform $n\in\Z_l$ that the part of $(n+im)$ above
$l$ is exactly that of $E$. Each such probability can be
computed modulo a finite power of $l$. With $\chi=\chi_{-4}$
put
\begin{equation}\label{eq:local}
 \lambda_l=(1-1/l)(1-\chi(l)/l),\qquad
       \frac{S_E(m)}{\N E}=\frac4\pi
                        \prod_l \frac{d_l(E,m)}{\lambda_l}.
\end{equation}
Here $\lambda_l$ is the proportion of units modulo $(l)$.
Write $c_l=(1-(1+\chi(l))/l)/\lambda_l$ and
$\kappa_l=\chi(l)/(l-1-\chi(l))$. Except for primes
dividing $m\N E$ the factors in the product are
$c_l=1+O(l^{-2})$. In particular $S_{(1)}(m)=\frS(m)$.

\begin{lem}\label{lem:density}
Write $E=(t e_0)$ with $t\ge1$ the integer content and
$e_0$ primitive. Then $S_E(m)=0$ unless $t\mid m$ and
$(m/t,|e_0|^2)=1$. For $t\mid m$, with $j=m/t$,
\begin{equation}\label{eq:expanded}
 S_E(m)=\frac4\pi\,t\prod_l c_l
       \prod_{l\mid |e_0|^2}
               \frac{\ind_{l\nmid j}}{(1-1/l)c_l}
       \prod_{\substack{l\mid j\\l\nmid |e_0|^2}}(1+\kappa_l).
\end{equation}
Uniformly in $1\le m\le N$ and $Z\ge L^2$,
\begin{equation}\label{eq:positive}
     \sum_{E:\, l\mid\N E\,\Rightarrow\, l\le Z}
                      \frac{S_E(m)}{\N E}\ll \log Z .
\end{equation}
\end{lem}

\begin{proof}
Divisibility by $E$ alone requires $t\mid m$ and fixes $n/t$
in one class modulo $|e_0|^2$, hence has density $t/\N E$
on such a line. The quotients $(n+im)/(t e_0)$ progress with
step $\ov{e_0}$ and satisfy $\Im(e_0 y)=j$. For
$l\nmid |e_0|^2$ the number of forbidden classes for the
quotient to be a unit is $1+\chi(l)$ if $l\nmid j$ and one
otherwise, by solving $x^2+j^2=0\bmod l$.

A prime dividing $|e_0|^2$ cannot be inert. At a split prime
one of the two components of $e_0$ is zero and the other
nonzero. A unit $y$ therefore forces $l\nmid j$, and then
one component of $y$ is fixed and nonzero while the other
runs freely. There is one forbidden class. At $l=2$ dividing
$|e_0|^2$, both coordinates of $e_0$ are odd and
$\Im(e_0 y)$ is the sum of the two coordinates of $y$
modulo two. Thus $j$ must be odd and then every quotient
is a unit there. Dividing the resulting probabilities by
$\lambda_l$ gives \eqref{eq:expanded}.

For \eqref{eq:positive}, sum first over all local parts
of $E$ above each $l\le Z$. These disjoint events have
total probability one. By Mertens' theorem and convergence
of the Euler product for $L(1,\chi)$,
$\prod_{l\le Z}\lambda_l^{-1}\ll\log Z$. Above $Z$ the
exceptional factors from $l\mid m$ have product
$\ll\exp(O(L/Z))$. This proves the claimed uniformity.
\end{proof}

\subsect{Reconstructing a periodic average}
For a function $P$ of period $q$ and modulus at most one,
write
\[
  \langle P\rangle_{E,q}=
     \frac1{|(\OO/(q))^\times|}
       \sum_{y\bmod q}^{*} P(\Im(e y)),\qquad E=(e).
\]
This is independent of the chosen generator. For any block
$\cI\subset[1,H]$ we have
\begin{equation}\label{eq:periodicS}
 \sum_{m\in\cI}P(m) S_E(m)
     =\frac4\pi \#\cI\,\langle P\rangle_{E,q}
                +O(qH^{3/4}(\N E)^{C}).
\end{equation}
In addition, for the residual sequence of
Section~\ref{sec:proj},
\begin{equation}\label{eq:tailS}
 \sum_{\N E\le X}\frac{\tau_j(E)}{\N E}
         \left|\sum_m b_m S_E(m)\right|\ll H T_*^{-1/4} L^C
\end{equation}
for any fixed $j$, with log exponent depending only on $j$.

To prove these estimates expand \eqref{eq:expanded} as
$S_E(m)=\sum_{d\mid m}s_E(d)$. For $\alpha=1/4,3/4$,
\begin{equation}\label{eq:dirS}
  \sum_d |s_E(d)|d^{-\alpha}\ll
     t^{1-\alpha}
       \prod_{l\mid |e_0|^2}\frac{1+l^{-\alpha}}{(1-1/l)c_l}.
\end{equation}
The other primes cost a convergent product because
$\kappa_l=O(1/l)$. Average the divisibility test times $P$
over its period. For $d\le H$ the error in an interval
is $O(q)$ per divisor by summing reduced periods of
$P(dj)$, and for $d>H$ the omitted average costs at most
$H/d$. This gives the error in \eqref{eq:periodicS} using
$\alpha=3/4$. For the mean, under uniform measure on both
coordinates at $l$ the required part of $E$ has probability
$\lambda_l l^{-v_l(\N E)}$. Conditional on this event the
point has the law of $e y$ with $y$ a uniform local unit,
by scaling the lattice. Thus the product in
\eqref{eq:local}, with the factor $\N E$ restored, gives the
stated unit average by the Chinese remainder theorem. One
can take finite products first since the divisor expansion
is absolutely summable with weight $1/d$.

For \eqref{eq:tailS}, divisors $d\le T_*$ give zero by
orthogonality. For the others the inner sum of $b_m$ over
multiples of $d$ is at most $H/\sqrt d$ by
\eqref{eq:projnorm}. Apply \eqref{eq:dirS} with $\alpha=1/4$.
After division by $\N E=t^2 |e_0|^2$ the sum over $t$ is
convergent even with $\tau_j((t))$, which has subpower
growth in $t$. The sum over primitive ideals costs at most
a power of $L$, by the Euler product with factors
$1+O(1/l)$ up to $X$. This proves \eqref{eq:tailS}.

\section{The residual test and the three prime factors}\label{sec:res}

Use $Z_3=X^{0.30}$. Let $g$ be the indicator of ideals
all of whose prime ideal factors have norm at least $Z_3$,
and put $v=g-\delta_1$. Up to norm $6X$ we have
$v^{*4}=0$. On the norm range in use the two identities are
\begin{align}
  \Lamb g&=(\log\N)(v-\tfrac12 v^{*2}+\tfrac13 v^{*3}),
                                                \label{eq:logg}\\
  a_{<Z_3}*(\mub g)
         &=a_{<Z_3}*(\delta_1-v+v^{*2}-v^{*3}),\label{eq:invg}
\end{align}
where $a_{<Z}$ restricts $a$ to ideals with all prime ideal
factors of norm $<Z$. These are the logarithm and the inverse
of the Euler product for $g$, respectively. In
\eqref{eq:logg} the logarithm of the norm multiplies the
coefficient of the full product.

The first left side differs from $\Lamb$ only at powers of
small primes. The second agrees with $a$ unless $p^2\mid |z|^2$
for a rational prime $p\ge\sqrt{Z_3}$. Indeed the large
part then consists of split primes with distinct rational
norms, is coprime in norm to the small part and is primitive.
More generally, at a threshold $Z$ the exceptional points
from such squares number
\begin{equation}\label{eq:square}
  \ll\sum_{\sqrt Z\le p\ll N}
       (NH/p^2+N/p+1)\ll NH/\sqrt Z+NL
\end{equation}
in the strip, by the at most three ideals of norm $p^2$.
In a sector replace $NH$ by $V$ and $N$ by $\sqrt X$.
With $Z=Z_3$ the cost is negligible even after fixed
logarithmic losses by \eqref{eq:divplane}. For $\Lamb$
the total error on powers of exponent at least two is
$O(N L^3)$ before such losses.

Use dyadic partitions on the $v$ variables and on the
small part $E$, taking $E=(1)$ of length one for
\eqref{eq:logg}. Define $R_3$ to be the term with three
$v$ variables restricted to the boxes
\[
                        D P_i<Y_* \quad(i=1,2,3)
\]
where $D$ is the length of $E$. Use exactly the coefficients
of \eqref{eq:logg} or \eqref{eq:invg}, including sign and
dyadic weights. Each $v$ variable is prime here, since its
norm is $O(X/Z_3^2)<Z_3^2$. The support assertions of
Section~\ref{sec:proj} follow from
$XD^2\asymp\prod_i(DP_i)$.

\begin{prop}\label{prop:res}
With the choices in Lemma~\ref{lem:group},
\[
    \sum_{z\ne0}(F-R_3-R_4)((z)) b_{\Im z} W(|z|^2/X)
                                      \ll_A NH L^{-A}.
\]
\end{prop}

\begin{proof}
For $R_4$ each of the four primes will be paired with its
own small cofactor, giving four separate divisor bounded
sequences. Group the original $E$ and two such sequences
against the other two sequences, before fixing $E$ or any
cofactor. A logarithm of the full product can be split
additively. Each group has length
$\gg X^{0.498}\gg Y_*$ and Lemma~\ref{lem:group} applies.
We treat all the other boxes of \eqref{eq:logg} and
\eqref{eq:invg} except $R_3$.

\subsect{Splitting the small part}
A group crossing $Y_*$ by adjoining a prime of norm $<Z_3$
has length $\ll Y_* Z_3$, so its complement has length
$\gg Y_*$ since $Y_*^2 Z_3\ll X^{0.98}L^{2D_1}$. To split
$E$ at such a crossing, order its prime ideal factors with
multiplicity by increasing norm, breaking ties in a fixed
order. Take the shortest prefix reaching the threshold.
The prefix is specified by its own product and last factor,
and the comparison of this last factor with the first of
the suffix. This rule counts the split once even within
a power of the same ideal. Only equality of boundary norms
can affect the multiplicativity of $a$ across the split.
For $\mu$ forbid equal boundary norms. For primitive
$\lambda$ allow equality only for the same split prime ideal.
For unrestricted $\lambda$ no correction is needed. These
rules follow because an inert prime ideal or two copies
of the ramified prime preclude primitivity, and conjugate
split primes together have a rational divisor.

Comparisons of ranks separate with logarithmic cost. Indeed
embed the ordered list, including any end marker, into a
cyclic group of more than twice its length and expand the
interval indicator of the difference by finite Fourier
series. The sum of absolute coefficients is $O(L)$ by the
geometric progression formula. The same applies to equalities
and comparisons of the underlying norms. Smooth weights
on products separate by Mellin inversion, with logarithmic
cost also for any fixed number of derivatives needed on a
free variable.

Thus if $D\ge Y_*$ split $E$ at a fixed small multiple of
$Y_*$ within the support and use Lemma~\ref{lem:group}.
In the remaining boxes any $v$ variable of length at least
$Y_*$ can be paired with its complement if that complement
has length at least $Y_*$. For three $v$ variables outside
$R_3$, pair $E$ and the appropriate variable against the two
others of product length $\gg Z_3^2$. If every length is
below $Y_*$ and there are at most two $v$ variables, the
only possibility is two since $Y_*^2=o(X)$. Append a
prefix of $E$ to one of them until crossing $Y_*$.
This is possible since the other variable has length
below $Y_*$, and gives two groups as above.

\subsect{Opening a single long variable}
It remains to treat a variable $\mathfrak w$ with
complementary length $T<Y_*$, possibly $T=1$.
Set $U=Y_*/T$. Expand the condition on $\mathfrak w$ by
inclusion-exclusion, proceeding through primes of norm
$<Z_3$ in decreasing order and stopping the product at
its first crossing of $U$. In the fixed total order of
prime ideals, let $p(\mathfrak d)$ denote the least one
dividing $\mathfrak d$, with $p((1))=+\infty$. The identity is
\begin{align*}
 g(\mathfrak w)
 &=\sum_{\substack{\mathfrak d\mid\mathfrak w\\
       \N\mathfrak d\le U}}' \mub(\mathfrak d)\\
 &\quad+\sum_{\substack{\mathfrak d\mid\mathfrak w\\
     \N\mathfrak d>U,\ \N(\mathfrak d/p(\mathfrak d))\le U}}'
   \mub(\mathfrak d)
     \ind_{p(\mathfrak w/\mathfrak d)\ge p(\mathfrak d)} .
\end{align*}
Primes on the sums restrict all factors of $\mathfrak d$
to norm $<Z_3$. Indeed for a stopped squarefree product
the unused smaller primes sum out to the displayed indicator.
This variable has norm $\asymp X/T$ and is never the unit.

In the first sum $\mathfrak w/\mathfrak d$ is free and
has length $\gg X/Y_*$, so the second case of
Lemma~\ref{lem:group} applies after smooth subdivision.
In the second sum combine $\mathfrak d$ with the complement
of length $T$. The resulting length is between $Y_*$ and
$Y_*Z_3$ up to constants, and the rank comparison separates
as above. This finishes the proof.
\end{proof}

\section{The periodic test at the limiting frequency}\label{sec:per}

We prove the angular estimate needed both for the strip
and for the second sector assertion of Theorem~\ref{th:sector}.
Use the smooth cutoffs $\Phi$ of Section~\ref{sec:sect}.
For the strip take $\Phi(z)=W(|z|^2/X)G(\Im z/H)$,
with $G$ a smoothed block indicator. For the sector take
the product of the smoothed radial and angular indicators.
Write
\[
  Q_0=\max(M_0,T_0),\qquad
  d=\log^+(Q_0^3/X),\qquad
        \rho=(\ell+d)/L,\qquad \Xi=\ell^2/\log\ell .
\]
This agrees with \eqref{eq:central} for the strip. We assume
\begin{equation}\label{eq:endrange}
  M_0 T_0\le X^{13/36-\delta},\qquad
                   d/L\ \text{sufficiently small}
\end{equation}
for fixed $\delta>0$ and the specified precision. In the
strip there is an absolute margin for the first inequality.
For the sector only primes will be needed here.

Let $P$ be of period $q\le T_*$, $|P|\le1$, taking
$P=1,q=1$ for the sector. Denote by $\Phi_0(R)$ the
angular average on $|z|^2=R$. For a sequence $U$ on
ideals define the linear functional
\begin{align}
 \cD(U)=\sum_{\afr} U(\afr)
    \left(\sum_{(z)=\afr}P(\Im z)\Phi(z)
        -4\langle P\rangle_{\afr,q}\Phi_0(\N\afr)\right).
                   \label{eq:difference}
\end{align}
For $\afr=E\bfr$ with $\bfr$ prime to $(q)$ we have
$\langle P\rangle_{\afr,q}=\langle P\rangle_{E,q}$,
by a change of unit in the average. This applies to the
initial sequences and the two final corrections, taking
the entire small cofactor for $E$. Between those steps
we will need \eqref{eq:difference} also on products in
which the remaining factors need not be prime to $(q)$.
The definition subtracts precisely the principal part
under the action of units at angular type zero, at every
radial frequency.

\subsect{Small factors and the initial sequences}
Set $Z_0=L^B$, $B>2D_0+2$, and write $g_0$ for the
indicator of ideals with no prime ideal factor of norm
$<Z_0$. Use the following unexpanded sequences.
\begin{itemize}
\item For $F=\Lamb$, take only $E=(1)$ and $U_E=\Lamb g_0$.
\item For $F=a$, take $\N E\le D_*=\exp(C_s\Xi)$
with all prime factors of $E$ of norm $<Z_0$, and put
$U_E=a(E)\mub g_0$.
\end{itemize}
The sum over $E\bfr=(z)$ of these coefficients gives $F((z))$
up to errors costing $O_A(VL^{-A})$ on the initial region,
for $B,C_s$ large enough. This follows for primes by the
prime power bound. For signs use the argument of
\eqref{eq:invg} and \eqref{eq:square} for $Z=Z_0$, now
using the full inverse $\mub g_0$. To truncate the small
part, for any $Z\ge3$ we have
\begin{equation}\label{eq:rankin}
 \sum_{\substack{\N\afr>D\\\N\pfr<Z\ \text{for all }\pfr\mid\afr}}
       \frac1{\N\afr}
 \ll (\log Z)^C \exp(-\log D/\log Z)
\end{equation}
for sufficiently large $Z$, by inserting
$(\N\afr/D)^{1/\log Z}$ and using the Euler product.
For the specific cutoff $Z_0$ we need a slightly stronger
version. With $\alpha=(\log\ell)/(2B\ell)$ the same argument
gives
\begin{equation}\label{eq:sharptail}
 \sum_{\substack{\N\afr>D_*\\\N\pfr<Z_0\ \text{for all }\pfr\mid\afr}}
       \frac1{\N\afr}
 \le \exp\left(-\frac{C_s}{2B}\ell
                          +O_B(\sqrt\ell\log\ell)\right),
\end{equation}
since $(\N\pfr)^\alpha\le\sqrt\ell$ in the Euler product
and the sum of reciprocal prime norms there is $O_B(\log\ell)$.
A discarded cofactor has a prefix of norm between $D_*$
and $Z_0 D_*$. For each such prefix \eqref{eq:lattice}
costs $O(V/\N\afr)$ since $Z_0D_*=X^{o(1)}$.
Apply \eqref{eq:sharptail} and Cauchy with \eqref{eq:divplane}.
This use of a prefix avoids summing a lattice remainder over
all possible discarded cofactors.

For each $U_E$ apply \eqref{eq:hb} with $g=g_0$, and
its version for $\Lamb g_0$. Separate the unit in every
variable and use smooth dyadic partitions, common to all
$E$ in a dyadic block of $\N E$. Use cutoffs as in
\eqref{eq:gevrey} for all fixed smooth partitions, for
example by differencing consecutive dilations of a smooth
step. Keep boxes with total length comparable to $X$ on
a fixed enlargement of the support. All nonunit lengths
are at least $Z_0/2$ with the usual choice of dyadic supports.

In a term where every $m_0$ variable is the unit we
combine all choices of unit places among the remaining
variables first. Put $v=g_0-\delta_1$. With $1$ standing
for $\delta_1$ and multiplication for convolution, their
polynomial in \eqref{eq:hb} is
\begin{equation}\label{eq:unitplaces}
 \sum_{j=1}^h (-1)^{j-1}\binom hj (1+v)^{j-1}
            =\frac{1-(-v)^h}{1+v}=\sum_{j=0}^{h-1}(-v)^j .
\end{equation}
Thus for signs, four nonunit variables give $a(E)v^{*4}$.
For primes, convolving first with $g_0\log\N=v\log\N$
gives $-v^{*3}*(v\log\N)$ at four variables. By symmetry
we use $-\tfrac14(\log\N)v^{*4}$, the logarithm being
taken on the full product. We do this before any further
selection among the ordered factors.

Write $U(\afr)=\sum_{E\bfr=\afr}U_E(\bfr)$.
Section~\ref{sec:reserve} defines $R_4$ from just these
four-variable terms.

\begin{prop}\label{prop:nonprincipal}
With the indicated choices, for any prescribed $A>0$,
\begin{equation}\label{eq:nonprincipal}
           |\cD(U-R_4)|\ll_A V L^{-A}.
\end{equation}
We take $R_4=0$ if $Q_0^3\le X\exp(-C_A\Xi)$ with a
sufficiently large constant. For the strip we also have
$|\cD(R_3)|\ll_A VL^{-A}$. This last assertion holds also
with the absolute values of its box weights and with a
fixed smooth majorant in place of the strip cutoff.
\end{prop}

\begin{proof}[The third correction]
Here $\log(\N E)\ll \rho L$ and the three prime lengths
are $X^{1/3+O(\rho)}$. At fixed $E$ their normalized
polynomials on every nonprincipal character have arbitrary
logarithmic saving individually. This follows from
\cite[Lemma 6.1]{Lines} for $\Lamb$ by removing prime
powers and the logarithm by smooth division. A logarithm of
the product can be split additively. Apply
\eqref{eq:triple} with $a=1/3$ in the base given by the
product of the three lengths. Indeed $K\le X^{1/3+O(\rho)}$
after Fourier truncation, so there is a fixed margin below
$13/36$, and the allowed excess in $Q$ holds on taking
$\rho$ small. At fixed $E$ the three prime variables
are units modulo $(q)$. Expanding $y\mapsto P(\Im(e y))$ on
those units, where $E=(e)$, and summing the associates
retains only admissible types. The subtraction in
\eqref{eq:difference} removes the principal character at
$k=0$. For the height integral take maxima on alternate
unit intervals.
The coefficients of the smooth test cost $O(V/X)$, the
finite character expansion costs at most $q^2$ and the
unnormalized product has scale $\asymp X/\N E$. Sum with
$\sum_E 1/\N E\ll L$ and increase the accuracy for all
fixed logarithmic losses. This proves the assertion.
\end{proof}

\subsect{Opening a roughness condition}
We prepare the proof of \eqref{eq:nonprincipal}. When
indicated, replace the condition of no prime factor of
norm below $Z$ on an ideal $\afr$ by
\begin{equation}\label{eq:open}
  \sum_{\substack{\mathfrak d\mid\afr\\
     \N\pfr<Z\ \text{for }\pfr\mid\mathfrak d\\
                 \Omega_i(\mathfrak d)\le r}}
                       \mub(\mathfrak d),\qquad r=\lceil C_r\ell\rceil ,
\end{equation}
where $\Omega_i$ counts prime ideal factors with multiplicity.
We will use this with $Z\le \exp(L^{9/10})$, also when
only a sublist of those prime ideals is to be excluded.
Then the sum uses just the primes on the list.
A discrepancy requires at least $r$ distinct such primes
in the original point. Each product of $r$ has norm
$\le\exp(O(\ell L^{9/10}))=X^{o(1)}$. Thus
\eqref{eq:lattice} and summation of reciprocals bound the
number of points by
\[
                   \ll V(C\ell)^r/r! .
\]
The same bound for the angular average follows on the
full annulus, where the weights in $\Phi_0$ are
$O(V/Y)$ in the sector case, or on the full fixed norm
range with weight $O(H/N)$ in the strip case. Every term
before and after opening, summed absolutely over all its
factorizations including $E$, is bounded by a fixed divisor
function times $L^C$. Use \eqref{eq:divplane} and Cauchy,
taking $C_r$ large in terms of the precision. We make
this approximation on the two sides of \eqref{eq:difference}
\emph{before} estimating any absolute Fourier sums. For the
specific threshold $Z_0$ we use instead all such divisors
of norm $\le D_*$. A discrepancy is negligible on both
sides by \eqref{eq:sharptail} and the prefix argument above.
The same reasoning permits us to discard terms in which
the product of all small prime ideal factors of any one
variable, including repetitions, has norm $>D_*$.

\subsect{Individual estimates on the retained factors}
A variable $m_0$ of length $P\ge X^{c_0}$ retains the
individual estimate with arbitrary logarithmic saving
at the nonprincipal characters. In fact
\[
     \mub g_0=\mub*\ind_{\N\pfr<Z_0\ \text{for all prime factors}}.
\]
For the second factor above $X^{c_0/2}$ use \eqref{eq:rankin}
with trivial counting of the first factor. Below this
threshold use \cite[Lemma 6.1]{Lines} on $\mub$, with
the sharp cutoff and polynomial heights allowed there.
All reciprocal sums cost only logarithms. We will also
use the estimate for a prime ideal variable of length
$P\ge\frac12\exp(L^{9/10})$ with polynomially shifted
height, at a nonprincipal character. In the proof of
\cite[Lemma 6.1]{Lines}, the shifted contour costs
$\ll P^{1-L^{-7/8}} L^C$, valid also here, since the
zero-free region uses the ambient bound on the height
and conductor. More precisely, the region
$\Re s\ge1-c L^{-3/4}$ used there follows from Coleman
\cite{Coleman} as stated in \cite[Theorem 2.5]{KOP},
with \cite[Lemma 2.12, arXiv version]{Mer} for bounded
archimedean parameters and \cite[Lemma 3.1]{KOP} for a
possible exceptional zero. The saving from the shift
is $\exp(-c L^{1/40})$.
Smooth any sharp norm endpoints to relative precision
$L^{-D}$, using $O(P L^{-D}+\sqrt P)$ for the lattice
count in the transition, then remove prime powers and
the logarithm. This gives arbitrary logarithmic saving
also on these shorter prime sums.

\section{Residues that need not be units}\label{sec:orbits}

Before opening $g_0$, every factor it allows is a unit
modulo $(q)$. After opening, the contributions from other
residues cancel only in the full divisor sum. We are about
to split that sum by the lengths of its quotients. The
correction must be common to all $q$, so we work on the
entire residue ring in this step.

Let $G=(\OO/(q))^\times$. For a character $\omega$ of $G$
and $r\in\OO/(q)$ put
\[
 V_{\omega,r}(y)=\frac1{|G|}\sum_{u\in G}\ov{\omega(u)}
                                   \ind_{uy\equiv r\bmod q}.
\]
It has modulus at most one and $V_{\omega,r}(uy)=
\omega(u)V_{\omega,r}(y)$ for $u\in G$. If
$z=c y_1\cdots y_s$ with $c$ fixed and $s\ge1$, then
\begin{align}
  \frac1{|G|}\sum_{u\in G}\ov{\omega(u)}P(\Im(uz))
   =\sum_{r_1,\ldots,r_s\bmod q} P(\Im(c r_1\cdots r_s))
                          \prod_{j=1}^s V_{\omega,r_j}(y_j).
                                          \label{eq:orbit}
\end{align}
Indeed the product of independent uniform units is uniform.
Summing the left side over $\omega$ recovers $P(\Im z)$.
Fourier expansion of $\Phi$ and addition of the four associates
retain only $\omega(i)i^k=1$. At $k=0$ the term with $\omega$
principal is exactly the subtracted average in
\eqref{eq:difference}. All the other terms are called
nonprincipal here. There are at most $q^{2s+2}$ finite
terms, a fixed power of $L$. A factor restricted to units
now carries a constant times $\omega$.

\subsect{A smooth estimate on a single orbit}
Write $V_1=V_{\omega,r}$ and consider
\[
       U_{P,V_1}(k,t)=\frac1{4P}\sum_{z\ne0}
             V_1(z)\ang{k}(z)|z|^{-2it} W(|z|^2/P)
\]
for the smooth weights of Section~\ref{sec:moment}.
Here $P$ denotes a length, distinct from the period-$q$
function in \eqref{eq:orbit}. On a spaced set of
nonprincipal frequencies with $K\le X^{13/36}$, for
$X^{0.245}\le P\le X^{0.255}$ we claim
\begin{equation}\label{eq:quarter}
   \sum_\cE |U_{P,V_1}|^4
          \llg \min\big(1, X^{-\eta}+QP^{-4/3}\big)
\end{equation}
for an absolute $\eta>0$. The individual bound
\eqref{eq:point} holds here without a subtraction.
The term at the dual origin vanishes by angular integration
or by the sum of $V_1$ over the residue ring. For the other
frequencies the proof of \cite[Lemma 4.1]{Lines} applies
unchanged to each translated lattice modulo $q$, since the
coefficient is constant there.

To use the band estimate, let $t_0$ generate $(r,q)$ and
put $q'=q/t_0$. The map from $G$ to the units modulo $q'$
is onto by the Chinese remainder theorem. The stabilizer
of $r$ is its kernel, so either $V_1$ vanishes or $\omega$
descends to a character $\omega'$ modulo $q'$. In the latter
case $V_1(z)$ is a constant of modulus at most one times
\[
                       \ind_{t_0\mid z}\,\omega'(z/t_0).
\]
This includes a unit modulus $q'$. In the fraction measure
of Section~\ref{sec:moment} divide numerator and denominator
by $t_0$ first. The parameters $P,\eta,D$ of that section
are all divided by $|t_0|^2$, keeping both widths and
$D^2/(P\eta)$ unchanged. The finite-part argument now uses
$q'$ in place of $q$. It works for Gaussian moduli, since
the remaining modulus $Q_*$ in Section~\ref{sec:frac} was
already Gaussian and only its norm enters the denominator
of the rationalized twist. In particular \eqref{eq:band}
holds with the original parameters up to logarithmic
losses. Equivalently one can carry out both divisions
together in the reduction following \eqref{eq:smoothed}.

The first entry of \eqref{eq:quarter} follows from
Lemma~\ref{lem:log} on the square, since $P^2\ge X^{0.49}$.
Here and for \eqref{eq:divordinary} one may absorb the orbit
function and an angular representative modulo four in
the coefficients. For bands up to $X^{0.182}$ combine
\eqref{eq:point} with \eqref{eq:divordinary}. The resulting
exponent is at most
\[
                 13/36+2(0.182)/3-2(0.245)+\eps<0 .
\]
Above this up to $P$, the second line of \eqref{eq:band}
saves a fixed power since $2(0.182)>13/36$. Above $P$ use
the first line, as $K\le P^{5/3}$. If $Q$ exceeds
$P^{4/3}L^{-10}$ the first entry of \eqref{eq:quarter}
already suffices. This proves \eqref{eq:quarter}.

\section{Cutting off the quotients before selecting primes}\label{sec:reserve}

We complete the proof of Proposition~\ref{prop:nonprincipal}.
After the physical approximations just described, every
frequency estimate is on a nonprincipal character. The
rectangle is that of \eqref{eq:geom} enlarged by fixed
powers of $L$, and the scale at fixed $E$ is $X/\N E$.
As in the proof for $R_3$, arbitrary logarithmic saving in
each normalized absolute product suffices. We may fix
extracted divisor variables when estimating a product,
summing their reciprocals afterwards. Their number in a
factorization is bounded independently of the truncation
order $r$. Each use of either truncation in
Section~\ref{sec:per} contributes a single divisor variable.
Whenever we open $g_0$, the cutoff is on the norm of the
divisor, $\N\mathfrak d\le D_*$, with no restriction on
its number of factors. We use \eqref{eq:open} with at most
$r$ factors only for an additional list of primes below.
Outside the four central lengths treated
below retain the condition that each variable governed by
$g_0$ is prime to $(q)$ when opening it. This is possible
since it was automatic before opening and we estimate
all the resulting terms together. The finite characters
therefore have the usual form on these boxes.

\subsect{An intermediate length}
If any nonunit variable other than $E$ has length at most
$X^{0.055}$, isolate it before opening its condition.
Keep all $m_0$ variables unchanged. On the other free
variables of length $\ge X^{c_0/2}$ open $g_0$ with the
norm cutoff just specified. For fixed divisors the quotient
variables are smooth on their new length scales. A norm
logarithm splits into the sum of the two logarithms.
The product of lengths remaining besides the isolated
factor and the extracted divisors is at least
$X^{0.945-o(1)}$. All remaining factors of length
$\ge X^{c_0}$ have the required individual bound by
Section~\ref{sec:per}. Apply Lemma~\ref{lem:isolate} at
$a=1/3$, $b=13/36$ with a smaller margin than
\eqref{eq:endrange}. Its second large values option applies
to the isolated factor with $Z_0=L^B$. This gives the
desired saving uniformly in the fixed divisors.

\subsect{Lengths away from a quarter}
Otherwise all $m_0$ variables are units. Call a box central
if it has four nonunit variables besides $E$ and their
length exponents in base $X$ are all within $0.001$ of
$1/4$. For a noncentral box open each free variable with
threshold $Z_0$. With $X'$ the product of the remaining
smooth lengths, we have
\[
  |\log(X'/X)|\le C'\Xi,\qquad
  K\le (X')^{13/36-\delta/2},\qquad
  \log Q\le \log Q_0+C''\ell .
\]
All remaining length exponents in base $X'$ are $\ge0.054$.
Use Proposition~\ref{prop:family} with $a=1/3$ and
$\gamma=C'''(\Xi+d)/L$ with $C'''$ fixed sufficiently
large. In the case of four factors at least one exponent
differs from $1/4$ by $0.0009$ or more. Thus even
\eqref{eq:exception4} saves a fixed power if $d/L$ is
sufficiently small.

\subsect{Four central lengths}
Here we use the operator \eqref{eq:difference} on the entire
residue ring. In each of the four variables $\afr_j$ open
$g_0$ by the sum of $\mub(\mathfrak d_j)$ on divisors
of norm $\le D_*$ with all prime factors of norm $<Z_0$,
as justified after \eqref{eq:open}. Write
$\afr_j=\mathfrak d_j\mathfrak y_j$. At fixed $E$ and
$\mathfrak d_j$ the quotients have smooth weights of lengths
between $X^{0.245}$ and $X^{0.255}$. Use \eqref{eq:orbit}
on these four factors. Norm logarithms split additively.

All four fourth moments cost at most powers of $L$, by
\eqref{eq:quarter}. If $Q_0^3\le X\exp(-C_A\Xi)$, one
length is $\gg (X/D_*^5)^{1/4}$ and its fourth moment saves
any power of $L$ when $C_A>5C_s+1$. H\"older suffices, so
we take $R_4=0$ in this case.

In the remaining case let $F_0$ be a fixed smooth function
between zero and one, equal to one on $(-\infty,1]$ and zero
on $[2,\infty)$, formed from the bumps of \eqref{eq:gevrey}.
Put $R=C_R(\ell+d)$ with $C_R\ge B$. We need only the part
weighted by
\begin{equation}\label{eq:newcut}
            \prod_{j=1}^4 F_0\left(
                    \frac{\log\N\mathfrak y_j-L/4}{R}\right).
\end{equation}
Indeed, telescope the complement. One length $P$ is
$\gg X^{1/4}\exp(R)$, so
$QP^{-4/3}\ll L^{C''}\exp((d-4R)/3)$. By \eqref{eq:quarter}
and H\"older this gives the desired saving for $C_R$
large enough. The scaled derivatives of the cutoff are
bounded independently of $C_R$. In particular no power
of $D_*$ is lost in the length condition on this factor.

\subsect{Extracting a prime}
Consider \eqref{eq:newcut}. If possible, extract from the
four quotients a prime ideal $\pfr$ of least norm $p$ among
those with
\[
                       Z_0\le p<X^{0.13}.
\]
We may sum over all four positions, requiring the remaining
four variables to have no prime factor of norm in $[Z_0,p)$.
Multiple choices at the same norm affect only points whose
norm is divisible by the square of a rational prime
$\ge\sqrt{Z_0}$. These have negligible cost on both sides
of \eqref{eq:difference}, by \eqref{eq:square},
\eqref{eq:divplane} and the angular weights as after
\eqref{eq:open}.

Split the prime dyadically, and place the shortened variable
in a pair with one other variable. Both this pair and the
remaining pair have norm lengths
\begin{equation}\label{eq:pairs}
             \gg X^{0.498-0.13-o(1)}>X^{13/36+\eta}
\end{equation}
for an absolute $\eta>0$. Smooth weights on products,
including the original weight involving $\pfr$, separate
by Mellin inversion with bounded cost for fixed smooth
cutoffs and at most logarithmic cost for logarithms. One
can insert separate smooth cutoffs equal to one on the
individual supports first. The additional heights here
can be truncated at fixed powers of $L$ by the choice
of partitions. The prime is a unit modulo $(q)$.
In each range of $p$ below, make any further physical
truncations first. Then, at fixed extracted divisors,
apply \eqref{eq:orbit} to the prime and the four remaining
variables, including all fixed factors in $c$.

\begin{enumerate}
\item For $p\le \exp(L^{9/10})$, open the four conditions
on the list $[Z_0,p)$ by \eqref{eq:open}. For each resulting
divisor the condition on its greatest prime norm relative
to $p$ separates by the finite Fourier series on ranks
used in Section~\ref{sec:res}. The extra phases affect
only the extracted divisors and $\pfr$. At fixed divisors
the remaining four variables are smooth, of lengths changed
by factors $X^{o(1)}$, so \eqref{eq:pairs} retains a
fixed margin. Off the exceptional set in Lemma~\ref{lem:rare}
on $\pfr$, the two pairs cost only logarithms by
Lemma~\ref{lem:log}. On the exceptional set use two sparse
second moments and the individual bound on a third smooth
factor by \eqref{eq:point} as in Section~\ref{sec:orbits}.
Indeed all four lengths are $\ge X^{0.249-o(1)}$ in this
range, while $Q\le K\le X^{13/36}$ even after the
logarithmic enlargements. Thus $Q^{1/3}P^{-1/2}$ saves a
fixed power for any of the four lengths $P$. The origin
vanishes also for a nonprincipal character at $k=0$.
The additional phases on the prime need only be bounded
in absolute value.

\item For $p>\exp(L^{9/10})$ keep the four conditions.
Here we need multiplicative phases on the prime. For each
of the other four variables let $b'$ be the least norm
at least $Z_0$ of a prime ideal dividing it, or $X^2$ if
there is none. Separate $p\le b'$ by a
Fourier series on $\log(b'/p)$ with period $O(L)$ large
enough to contain the range with room to spare. Since the
integers compared are $\le X^C$, distinct logarithms have
distance $\gg X^{-C}$. Smooth the step just to the left
of zero on scale $X^{-C-2}$, so equality is included.
The Fourier coefficients have sum of absolute values
$O(L)$ by the first derivative bound in $L^1$ up to
polynomial index and two integrations by parts thereafter.
Truncate at a sufficiently large polynomial index with
arbitrary power accuracy. This gives a polynomial height
shift on $\pfr$ and bounded separate phases on the four
variables. Use the individual prime estimate at the end
of Section~\ref{sec:per}, since changing the height
does not change the character's type or finite part.
The two pairs cost logarithms by \eqref{eq:pairs} and
Lemma~\ref{lem:log}.
\end{enumerate}

\subsect{Reuniting the divisors}
We are left with the terms of \eqref{eq:newcut} for which
there is no prime to extract. Let $e_j$ be the part of
$\afr_j$ on prime ideals of norm $<Z_0$. We may take
$\N e_j\le D_*$ for each $j$, by the physical error bound
following \eqref{eq:open}. Now $\afr_j/e_j$ has norm
$>1$ and $<X^{0.26}$, and all its prime ideal factors have
norm $\ge X^{0.13}$. Thus $\afr_j=e_j\pfr_j$ with $\pfr_j$
prime. Every divisor $\mathfrak d_j\mid e_j$ was allowed.
For $p_j=\N\pfr_j$ the sum of its weights is
\begin{equation}\label{eq:mobdiff}
 W_e(p)=\sum_{\mathfrak d\mid e}\mub(\mathfrak d)
       F_0\left(\frac{\log(p\,\N(e/\mathfrak d))-L/4}{R}\right),
                 \qquad e=e_j,\quad p=p_j .
\end{equation}

Set $\Delta=E e_1 e_2 e_3 e_4$. The fourth correction is
the sum over ordered quadruples of these pairs, at
$\afr=\Delta\prod_j\pfr_j$, of
\begin{equation}\label{eq:fourcorr}
 \left(\prod_{j=1}^4 W_{e_j}(p_j)\right)
     \begin{cases}
           -\tfrac14\log\N\afr& F=\Lamb,\quad E=(1),\\
            a(E)& F=a .
     \end{cases}
\end{equation}
Use the small factors $E,e_j$ just specified and
$X^{0.249}\le p_j\le X^{0.251}$. Denote the part with given
$\Delta$ by $R_{4,\Delta}$ as in \eqref{eq:Rj}.
To see that this is the full selection, a nonzero term
with $\N\afr\asymp X$ requires
\begin{equation}\label{eq:window}
   cX^{1/4}\exp(-6R)/\N\Delta \le p_j
                  \le X^{1/4}\exp(2R).
\end{equation}
The upper bound follows from the support of $F_0$ and the
lower bound from the other three upper bounds. For $d/L$
small enough and $X$ sufficiently large, $\N\Delta\le D_*^5$
and \eqref{eq:window} put the $p_j$ strictly within the
stated range. Every dyadic box of the $e_j\pfr_j$ meeting
this support is central, so the four partitions sum to
one. Conversely every retained term has this form. In
particular no period or block enters \eqref{eq:fourcorr}.
Each pair $e_j\pfr_j$ carries a separate divisor bounded
coefficient as used in Proposition~\ref{prop:res}.

In these arguments first fix the target savings after all
geometric and character expansions. The log exponents in
the ordinary counts of boxes, divisor moments, and uniform
bounds for the two pairs are independent of $B,C_r,C_s$.
The norm lengths of the large smooth variables are rescaled
after fixing each extracted divisor, with supports in fixed
compact sets. Rank separation and the separate Fourier
series on logarithms cost fixed powers of $L$ independent
of these choices. Choose the large value threshold and
the sparsity exponent, then $C_r,B$ sufficiently large,
then $C_s$ and finally $C_R$ and the constant for omitting
the fourth correction. Restrict $d/L$ afterwards. This proves
\eqref{eq:nonprincipal}.\qed

\section{The cost of four M\"obius differences}\label{sec:diff}

The new cutoff \eqref{eq:newcut} reduces the length of the
prime ranges, but gives four small cofactors in return.
We show that summing over them costs a bounded factor. In
particular the contribution from those of norm much larger
than a power of $L$ is controlled in the same calculation.

Write $U=\log Z_0=B\ell$ and
\[
  M(e)=\sup_{x\in\R}
       \left|\sum_{\mathfrak d\mid e}\mub(\mathfrak d)
                  F_0(x-\log\N\mathfrak d/R)\right|.
\]
Thus $|W_e(p)|\le M(e)$ and $M((1))=1$. Below, all small
ideals have only prime ideal factors of norm $<Z_0$. Their
norms need not be truncated.

\begin{lem}\label{lem:diff}
For every fixed integer $k\ge0$, with $\Delta=E e_1\cdots e_4$
and $1\le m\le N$, we have
\begin{equation}\label{eq:diff}
 \sum_{E,\mathbf e}
   \frac{S_\Delta(m)}{\N\Delta}
   \left(1+\frac{\log\N\Delta}{U}\right)^k
      \prod_{j=1}^4 M(e_j)
    \ll_k \begin{cases}
           \frS(m)& E=(1),\\
           U& E\ \text{arbitrary}.
        \end{cases}
\end{equation}
All five variables are small ideals. With $S_\Delta(m)$
replaced by one, the bounds are $O_k(1)$ and $O_k(U)$.
\end{lem}

\begin{proof}
For $e\ne(1)$ the constant term cancels. Apply Fourier
inversion to $F_0'$ and integrate the translations. With
the convention of inversion in $\exp(isx)$ this gives
\[
 M(e)\le\frac1{2\pi}\int_\R
  \frac{|\wh{F_0'}(s)|}{|s|}
   \prod_{\pfr\mid e}\min(2, |s|\log\N\pfr/R)\dd s .
\]
Indeed each prime ideal contributes one difference multiplier
$1-\exp(-is\log\N\pfr/R)$. Since $R\ge U$, for $|s|<1$
we may cancel the denominator using one factor. Thus for
all $e$, including the unit,
\[
 M(e)\ll\int_\R |\wh{F_0'}(s)|
    \prod_{\pfr\mid e}\min(2,(1+|s|)\log\N\pfr/U)\dd s .
\]
For the unit use $\wh{F_0'}(0)=-1$. By rapid decay it
suffices to prove \eqref{eq:diff} with the four products
in this integral and polynomial losses in $T_j=1+|s_j|$.
Majorize the power in \eqref{eq:diff} by $O_k((\N\Delta)^{1/U})$.

Fix a rational prime $l\le Z_0$ and use the local
probabilities $d_l$ of \eqref{eq:local}. If $D$ is the
part of $\Delta$ at $l$ and $\N D=l^h$, divisibility
alone gives
\[
           d_l(D,m)\le l^{-\lceil h/2\rceil}
\]
by the content formula of Lemma~\ref{lem:density}. Also
$d_l((1),m)\ge1-2/l$ for odd $l$, and it equals $1/2$
for $l=2$. There are at most polynomially many choices
in $1+h$ for $D$ and its distribution among the five ideals.
For any fixed $C$ and large $U$ we have
\[
 \sum_{h\ge1}(1+h)^C l^{-\lceil h/2\rceil+h/U}\ll_C 1/l,
\]
by pairing consecutive terms starting with $h=1$ and using
$l^{2/U}\le\exp(2)$. There are at most two prime ideals per
rational prime and at most eight difference factors there.

For $E=(1)$ divide by the product for $\frS(m)$. At a
nontrivial local factor at least one $e_j$ supplies a
difference. The local upper bound including the trivial
term is therefore
\begin{equation}\label{eq:localdiff}
       1+\frac{C}{l}\sum_{j=1}^4
                    \min(1,T_j\log l/U).
\end{equation}
For arbitrary $E$, first take out
$\prod_{l\le Z_0}\lambda_l^{-1}\ll U$. The factors above
$Z_0$ have bounded product as in \eqref{eq:positive}.
At $l\le Z_0$ the terms with all four $e_j$ locally trivial
cost at most
\[
      \sum_D d_l(D,m)l^{h/U}\le
                         1+O\left(\frac{\log l}{lU}\right),
\]
since the unrestricted probabilities sum to one and
$l^{h/U}-1\le(h\log l/U)l^{h/U}$. The nontrivial terms
have the same bound as the second term of
\eqref{eq:localdiff}. For the assertion without $S_\Delta$
use the identical proof with the local probabilities
$\lambda_l/\N D$, with unit local mass $\lambda_l$.

Finally for $T\ge1$ we have
\[
        \sum_{l\le Z_0\ {\rm prime}}\frac{\min(1,T\log l/U)}l
                                  \ll 1+\log T
\]
by splitting at $\exp(U/T)$ and using Chebyshev and
Mertens. This gives the required polynomial losses.
\end{proof}

By \eqref{eq:window} and Chebyshev, each free sum over
a prime ideal in \eqref{eq:fourcorr} with reciprocal norm
weight costs
\begin{equation}\label{eq:freecost}
        \ll (R+\log\N\Delta)/L
            \ll \rho(1+\log\N\Delta/U).
\end{equation}
Lemma~\ref{lem:diff} therefore allows us to charge just
$O(\rho)$ for each such prime after summing the small
factors. We will use three free sums in the projected
correction and two on the physical region.

\section{Restoring the mean separately on each line}\label{sec:ang}

In this section write $E$ for the whole cofactor in
\eqref{eq:Rj}, thus $E=\Delta$ when $j=4$. In the strip define
\[
  W_*=\int_{\R}W(x^2)\dd x,\qquad
  D_{j,E}(W)=\sum_{\mathfrak d}
        \frac{R_{j,E}(\mathfrak d) W(\N(E\mathfrak d)/X)}
                              {\sqrt{\N(E\mathfrak d)}} .
\]
For the triple we have
\begin{equation}\label{eq:D}
         |D_{3,E}(W)|\ll \frac{N L^{\iota-1}}{\N E}\rho^2 .
\end{equation}
Indeed, Chebyshev gives a sum $\ll\rho$ of reciprocal prime
ideal norms in $[cX/Y_*^2,CY_*]$, since the logarithm of
the endpoint ratio when nonempty is $O(\ell+d)$. Fix two
primes, then use Chebyshev for the last, gaining $1/L$.
The dyadic weights have bounded overlap. For the quadruple
fix the five small factors of \eqref{eq:fourcorr} with
product $\Delta$. The same calculation with three free
prime ideals gives the bound
\begin{equation}\label{eq:Dfour}
 \frac{C N L^{\iota-1}}{\N\Delta}
     \rho^3(1+\log\N\Delta/U)^3\prod_{j=1}^4 M(e_j)
\end{equation}
for that contribution to $D_{4,\Delta}(W)$, by
\eqref{eq:freecost}. Both bounds allow absolute values
inside the sums and any fixed enlargement of the support.
A cruder bound for either $D_{j,E}$ is $N L^C\tau_h(E)/\N E$
for some fixed $h,C$, by the divisor bound on the weights.

It follows on every line that
\begin{equation}\label{eq:projcost}
 \sum_E S_E(m)|D_{j,E}(W)|\ll
     \begin{cases}
       N\rho^2\frS(m)& j=3,\quad F=\Lamb,\\
       N\rho^3\frS(m)& j=4,\quad F=\Lamb,\\
       N\rho^3& j=3,\quad F=a,\\
       N\rho^3\ell/L& j=4,\quad F=a .
     \end{cases}
\end{equation}
For $j=3$ take $Z\ge L^2$ in \eqref{eq:positive} large
enough to cover all $\N E\ll\sqrt{Y_*^3/X}$, so
$\log Z\ll \rho L$. For $j=4$ use Lemma~\ref{lem:diff}.

\begin{prop}\label{prop:restored}
Let
\[
  \cL_m(W)=\sum_{n\in\Z}(F-R_3-R_4)((n+im)) W((n^2+m^2)/X).
\]
For the common choices above and any prescribed precision
$A$ we have
\begin{equation}\label{eq:restored}
 \sum_{m\le H}\left|\cL_m(W)-\iota N W_*\frS(m)
       +\sum_{j=3,4}\sum_E S_E(m)D_{j,E}(W)\right|
                  \ll_A NH L^{-A}.
\end{equation}
\end{prop}

\begin{proof}
Test against $u_m$ of modulus at most one. For $b$ use
Proposition~\ref{prop:res}. For $p$ take one periodic
component $P$ on one block $\cI$. Smooth the block by
$G(m/H)$ on scale $L^{-D}$ in the scaled variable, using
the cutoffs of Section~\ref{sec:sect}, with transitions
inside the block so that $m=0$ is excluded. The cost is
$\llg N(1+HL^{-D})$ by the divisor moment bound on a
single line from \cite[Lemma 15.1]{Lines}, so we may choose $D$ after the projection.
At $R\asymp X$ the zero angular coefficient is
\begin{equation}\label{eq:phi0}
   \Phi_0(R)= W(R/X)
     \left(\frac{H}{\pi\sqrt R}\int_\R G(y)\dd y
                        +O((H/N)^3)\right).
\end{equation}
Indeed the two arcs by the real axis each have Jacobian
$(H/\sqrt R)(1-H^2 y^2/R)^{-1/2}$ in the variable $y$.
The error costs a power saving even for divisor bounded
weights summed over the entire disk.

Use Proposition~\ref{prop:nonprincipal} on this component,
including the preliminary replacement by the $U_E$.
In the initial sequences and in both corrections, all the
ideals left after extracting the entire $E$ are prime to
$(q)$, since $q\le T_*$ and their prime norms exceed $q^2$.
In particular we can average over units even for $E$
divisible by primes of $q$. By \eqref{eq:phi0} the
contribution for a correction, before its minus sign,
is, up to arbitrary logarithmic accuracy,
\[
       \sum_E \frac4\pi \#\cI\,\langle P\rangle_{E,q} D_{j,E}(W).
\]
Here $H\int G=\#\cI+O(1+HL^{-D})$. By
\eqref{eq:periodicS} this becomes
$\sum_{m\in\cI}P(m)\sum_E S_E(m)D_{j,E}(W)$.
Indeed $q\le T_*$, $\N E\le X^\epsilon$ with $\epsilon$
as small as needed on restricting $\rho$, and the saving
$H^{1/4}$ absorbs the power of $\N E$ in the error, by
the crude bound after \eqref{eq:Dfour}. The number of components is $O(T_*^8)$.

For the initial sequences $U_E$ themselves the required
radial sum is
\[
 \sum_{\bfr}\frac{U_E(\bfr)W(\N(E\bfr)/X)}
                       {\sqrt{\N(E\bfr)}}
      =\iota \ind_{E=(1)}N W_*+
                         O_{D'}\!\left(\frac{N L^{-D'}}{\N E}\right).
\]
For primes this is \cite[Lemma 6.1]{Lines} at the principal
character, since $\int_0^\infty W(y)y^{-1/2}\dd y=W_*$.
Omitting the small prime powers is harmless. For signs
apply the same estimate to $\mub$ after the small factor
expansion of $\mub g_0$ at the end of Section~\ref{sec:per},
using \eqref{eq:rankin}. The individual estimate here allows
the logarithmically varying $W$. This follows also by first
putting a fixed cutoff equal to one on the support and
using Mellin inversion, with polynomially bounded heights
and logarithmic cost, applying the fixed cutoff estimate
at each height. The main term in the prime case is restored
by \eqref{eq:periodicS} with $E=(1)$.

Finally replace $p_m$ by $u_m$ in all restored terms using
\eqref{eq:tailS} and the same crude divisor bound. The required $D_0$
is determined by the precision and absolute log exponents,
independently of the later choices. Taking the supremum
over the line weights proves \eqref{eq:restored}.
\end{proof}

\subsect{The mean size of the actual third correction}
Put
\[
  B_{j,m}=\sum_{\substack{n\in\Z\\X/2\le n^2+m^2\le6X}}
                              |R_j((n+im))|.
\]
A positive smooth majorant of this strip, with $q=1$,
and the absolute box weight assertion for $R_3$ in
Proposition~\ref{prop:nonprincipal} give
\begin{equation}\label{eq:mean3}
        \sum_{m\le H}B_{3,m}\ll
           \begin{cases}
              NH\rho^2 & F=\Lamb,\\
              NH\rho^3 & F=a.
           \end{cases}
\end{equation}
Indeed the angular mean costs $O(H/N)$ at each norm.
Use \eqref{eq:D} with absolute weights and
$\sum_{\N E\ll\sqrt{Y_*^3/X}}1/\N E\ll \rho L$ when
the boxes are nonempty. This gives one more small factor
than the bound below for a single line.

\section{A common sieve and the third correction on one line}\label{sec:three}

The remaining task for the line estimates is to count the
actual products of primes. We use one upper bound sieve for
all lines. Allowing its coefficients to depend on $m$ would
obstruct the argument of Section~\ref{sec:four}.

\subsect{One Selberg square}
Put $z_*=X^{0.01}$. For split rational primes $l\le z_*$
use events of probabilities $\alpha_l=2/l$. There are real
weights $\lambda_d$ on squarefree products of these primes,
$d\le z_*$, such that $\lambda_1=1$, $|\lambda_d|\le\tau(d)^C$
and the random variable
\[
             \cW=\left(\sum_{d\le z_*}\lambda_d
                 \prod_{l\mid d}\ind_{\text{event at }l}\right)^2
\]
has expectation $\ll 1/L$ for independent events.
It majorizes the indicator of avoiding all the events.
Indeed write $\alpha(d)=\prod_{l\mid d}\alpha_l$,
$g(d)=\prod_{l\mid d}\alpha_l/(1-\alpha_l)$ and
$G=\sum_{d\le z_*}g(d)$ on this support. Expanding
$\alpha([d,e])$ gives the expectation
\[
       \sum_{r\le z_*}\frac1{g(r)}
           \left(\sum_{r\mid d}\lambda_d\alpha(d)\right)^2 .
\]
Set the inner sum to $\mu(r)g(r)/G$ and invert. This gives
$\lambda_1=1$, $|\lambda_d|\le g(d)/\alpha(d)$ and expectation
$1/G$. To see $G\gg L$, use all products of primes from the
list up to $X^\epsilon$ for a small fixed $\epsilon$.
Their full mass is $\asymp_\epsilon L$ by Mertens' theorem
modulo four. The mean of $\log d$ under this measure is
$\sum_{l\le X^\epsilon,\,l\ {\rm split}}(2/l)\log l
\ll \epsilon L$ by Chebyshev. Thus at least half the mass
lies below $z_*$ for sufficiently small $\epsilon$.

\subsect{The law on a progression}
Fix $E=(t e_0)$ as in Lemma~\ref{lem:density}, and one or
two more split prime ideals with product $(v)$ and rational
prime norms of product $P_v=|v|^2$. Suppose these primes
exceed $H$ and $z_*$, are coprime to $\N E$ in norm and
contain no pair of conjugates. The empty choice $v=1$
is also allowed. In our applications $\N E<X^{0.01}$,
all remaining prime factors have norm $>z_*$ and are split.
Divisibility by $E(v)$ has line density $t/(\N E\,P_v)$
if $t\mid m$. For the quotient $y=(n+im)/(t e_0v)$ to
be a unit at small primes it is necessary that
$(j,|e_0|^2)=1$ with $j=m/t$. Assume these conditions,
discarding the line for this cofactor otherwise.

Use $\cW$ with events $l\mid |y|^2$ and impose also that
no inert rational prime divide $y$. Only primes dividing
$j$ can be inert divisors, since $\Im(e_0v y)=j$.
In the progression for $n$ determined by $E(v)$ the
probabilities at split primes are $2/l$ except at
$l\mid j|e_0|^2$ where they are $1/l$, by the calculation
of Lemma~\ref{lem:density}. At each inert $l\mid j$ the
forbidden probability is $1/l$. These local laws are
independent in the density calculation by the Chinese
remainder theorem. On lowering a probability from $2/l$
to $1/l$ the ratio of the two Bernoulli laws is at most
$(l-1)/(l-2)$ on both outcomes. Positivity of the square
therefore bounds the total majorant density by
\begin{align}
 &\ll \frac{t}{L\,\N E\,P_v}
      \prod_{\substack{l\mid j|e_0|^2\\l\ {\rm split}}}
                   \frac{l-1}{l-2}
      \prod_{\substack{l\mid j\\l\ {\rm inert}}}(1-1/l)
       \ll \frac{S_E(m)}{L\,\N E\,P_v}.
                                      \label{eq:densitysieve}
\end{align}
The last comparison uses \eqref{eq:expanded}, including
the bounded factor at two. For the empty choice $E=(1)$,
$v=1$ the same comparison applies without any restriction
on $H$.

\subsect{One additional prime fixed}
For $B_{3,m}$ discard all triples with an inert prime.
Such a prime has norm $p^2$ with $p\gg X^{0.15}$ and
requires $p\mid n,m$, giving $O(N L^C X^{-0.15})$ cost
on each line. Conjugate pairs are impossible since their
rational prime exceeds $H$. Fix $E$ and one of the three
split prime ideals, with norm $p$. Apply
\eqref{eq:densitysieve} with $P_v=p$ on $|n|\le3N$.
In expanding the square each least common multiple is
at most $X^{0.02}$, with at most a divisor power of
classes. Inclusion-exclusion over inert divisors of $j$
costs at most $\tau(j)$ further terms. Thus the integer
count is bounded by
\begin{equation}\label{eq:onecount}
        \ll \frac{N S_E(m)}{L\,\N E\,p}+O_\eps(X^{0.02+\eps}) .
\end{equation}
The number of choices of $p$ and its ideal is $O(X^{0.35})$,
and the number of $E$ is $O(X^{0.01})$ for small $\rho$.
The sum of all rounding errors saves a fixed power of $X$
relative to $N$. The remaining multiplicity is bounded.
Sum the reciprocals of $p$ at cost $O(\rho)$, restore
$L^\iota$ and use \eqref{eq:positive} as in
\eqref{eq:projcost}. We obtain
\begin{equation}\label{eq:one3}
              B_{3,m}\ll
                  \begin{cases}
                    N\rho\,\frS(m)&F=\Lamb,\\
                    N\rho^2&F=a.
                  \end{cases}
\end{equation}
The same calculation without a fixed prime gives the
upper bound $O(N\frS(m))$ for the log prime sum on
$[N,2N]$ on every line with $1\le m\le N$. Indeed such
primes exceed $z_*$ and are split.

\section{Two additional primes on a set of lines}\label{sec:four}

Fixing two primes in $R_4$ creates a modulus which can
exceed the length of one line. The point is to sum the
rounding errors after testing an arbitrary set of lines.

\begin{lem}\label{lem:divlines}
For $|u_m|\le1$ supported on $1\le m\le H\le N$ and a fixed
$J\in C^\infty_c(\R)$, write $\mathfrak d=t\mathfrak e$
with integer content $t$ and primitive $\mathfrak e$ of norm
$r$. For $1\le D\le X^{0.58}$,
\begin{align}
  \sum_{\N\mathfrak d\le D}
   \left|\sum_m u_m\sum_{\mathfrak d\mid(n+im)}J(n/N)
       -\frac{N}{tr}\int_\R J \sum_{t\mid m}u_m\right|
         \ll_\eps X^\eps \sqrt{DNH}.                \label{eq:divlines}
\end{align}
A fixed divisor bound on the outside of each absolute value
is allowed.
\end{lem}

\begin{proof}
Divide $N,H$ and the two coordinates by $t$, retaining
only $m$ divisible by $t$. The claimed estimate at content
one, applied with $D/t^2$, gives a convergent factor $t^{-2}$.
For primitive $\mathfrak e$ of norm $r\asymp R$ the
condition is $n\equiv v_{\mathfrak e}m\bmod r$ with
$v_{\mathfrak e}^2\equiv-1\bmod r$. The fractions
$v_{\mathfrak e}/r$ have bounded multiplicity in arcs of
length $1/R$. Indeed choose a generator $a+ib$ with
$|b|\asymp\sqrt R$. Then $bv_{\mathfrak e}=a+c r$, so
$ca\equiv-1\bmod b$. Thus $v_{\mathfrak e}/r$ is within
$O(1/R)$ of the reduced fraction $c/b$. The latter fractions
are separated by $\gg1/R$ when distinct, and for fixed
$c/b\bmod1$ there are boundedly many $a$ in the allowed
range. Small $R$ is immediate. Consequently the additive
large sieve has constant $O(R+U)$ for a sum of length
$U$, as in \cite[Section 13]{Lines}.

Poisson in $n$ gives exactly the subtracted term at
frequency zero. For $|h|\asymp J_1\ge1$ separate
$(N/r)\wh J(hN/r)$ in the two scaled arguments $r/R,h/J_1$
by Fourier series, with sum of absolute coefficients
$\ll_B (N/R)(1+J_1N/R)^{-B}$ for each fixed $B$.
The remaining coefficients at $hm=l$ are bounded by
$\tau(|l|)$, with positive and negative frequencies
treated separately. By Cauchy and the large sieve the cost
is, up to a power of $\log(2J_1N)$,
\[
 \ll_B \frac NR(1+s)^{-B}\sqrt{R(R+J_1H)J_1H}
       \ll_B\sqrt{RNH}\,(1+s)^{1/2-B}\sqrt{s},
      \qquad s=J_1N/R .
\]
Here $H\le N$. Sum in $J_1$ and $R$ and use the subpower
divisor bound for the optional outside weights.
\end{proof}

\begin{prop}\label{prop:physical4}
For every subset $\cM\subset[1,H]\cap\Z$, for some fixed
$\eta>0$,
\begin{equation}\label{eq:subset}
  \sum_{m\in\cM}B_{4,m}\ll
    NH X^{-\eta}+
           \begin{cases}
          N \rho^2\displaystyle\sum_{m\in\cM}\frS(m)&F=\Lamb,\\
          N \rho^2(\ell/L)\,\#\cM&F=a .
           \end{cases}
\end{equation}
\end{prop}

\begin{proof}
By \eqref{eq:square} we may discard inert factors and
conjugate pairs among the four primes with a power saving,
as each rational prime involved is $\gg X^{0.12}$ and all
multiplicities are divisor bounded. Fix $E,e_1,\ldots,e_4$
in \eqref{eq:fourcorr} and denote their product by
$\Delta=(t e_0)$ as in Lemma~\ref{lem:density}. Majorize
the four differences by $\prod_j M(e_j)$ and choose two
split prime ideals from \eqref{eq:window}, allowing a
repetition of the same ideal.
Write $(v)$ for their product. Its norm is $\le X^{0.52}$
and the two rational primes exceed $H$. There are boundedly
many remaining factorizations for a given point, so apply
the majorant of Section~\ref{sec:three} to the quotient by
$\Delta(v)$. The line weight for \eqref{eq:divlines} is the
indicator of $\cM$ with $t\mid m$ and $(m/t,|e_0|^2)=1$.
In particular it can depend on $\Delta$ but is independent of
the chosen large primes. Take $J\ge0$ fixed and at least
one on $[-3,3]$.

Expand the Selberg square. Each split prime event on the
quotient is the sum of the two ideal divisibility tests
minus the test for the rational ideal $(l)$. The norm
inserted by a squarefree least common multiple of size
$\le X^{0.02}$ is thus at most $X^{0.04}$. For the inert
part use inclusion-exclusion by rational ideals $(d)$ on
the quotient, truncated at $d\le X^{0.005}$. This costs a
further norm factor at most $X^{0.01}$. Discarded terms
require $d\mid n,m$. Even with divisor weights, the cost
in the strip is
\[
        \ll_\eps X^\eps\sum_{X^{0.005}<d\le H}(N/d+1)H/d
                                       \ll NH X^{-0.004}
\]
for sufficiently small $\eps$. The same truncation can be
undone in the densities. Indeed for each $d$ the density
vanishes unless $td\mid m$, and is at most
$t/(\N\Delta\,P_v d)$ before the split sieve. The split
expansion has absolutely summed densities at most
a power of $L$, by the divisor bound on its coefficients
and the probabilities at most $2/l$. Sum first over
$m$ divisible by $td$, then over $d$, the two primes and
the five small ideals by reciprocal norms, allowing divisor
weights.

The resulting ideal modulus has norm at most
$D_*^5 X^{0.57}<X^{0.58}$. At fixed small factors the multiplicities
and coefficients for each ideal in the expanded count
are divisor bounded, by grouping the factors of that ideal.
All tests are divisibilities of the original point.
Use Lemma~\ref{lem:divlines}. Since $NH\ge X^{0.66}$ and
$D_*=X^{o(1)}$, the total error after summing over
the five small factors and restoring $L^\iota$ saves a fixed power of $X$.

The zero terms in this application are precisely the
progression densities of \eqref{eq:densitysieve} with
$\Delta$ in place of its $E$. Use \eqref{eq:freecost} on
each of the two reciprocal prime sums. After restoring
$L^\iota$, the density cost on each retained line is
bounded by a constant times
\[
  N L^{\iota-1}\rho^2\,
    \frac{S_\Delta(m)}{\N\Delta}
     (1+\log\N\Delta/U)^2 \prod_{j=1}^4 M(e_j).
\]
Use Lemma~\ref{lem:diff} with $E=(1)$ for primes and
arbitrary $E$ for signs. This proves \eqref{eq:subset}.
\end{proof}

\section{Maxima on lines and the endpoint in a sector}\label{sec:finish}

\subsect{Proof of Theorem~\ref{th:lines}}
Still in \eqref{eq:central}, take a grid of mesh $L^{-D}$
in $[1/2,6]$, where $D>A+5$ for the desired final
precision $A$. Use the $O(L^{2D})$ interval tests rounded to
this grid and smoothed on the same scale, omitting empty
intervals. Work with precision $A+2D+5$ in
Proposition~\ref{prop:restored}. These choices are made
before either correction. In particular $C_R$ and all
implicit constants in their bounds are fixed independently
of the line and interval.

On a given line the norm interval corresponding to
$I\subset[N,2N]$ has scaled endpoints $(x^2+m^2)/X$.
Each end transition costs $O(1+NL^{-D})$ points since
$x\asymp N$. Use the full-line test and divide by two,
since the weights are invariant under conjugation and
units, and $n=0$ is outside the support. For the main
term $NW_*/2=|I|+O(N L^{-D}+H^2/N)$ since $m^2/X\le H^2/X$.
The cost of these changes is admissible even with the
factor $O(L)$ on the coefficients and $\frS(m)\ll L$.
For prime powers of exponent at least two the full region
costs $O(N L^3)$ as before.

Sum the absolute errors of \eqref{eq:restored} over the
grid. For each line take the maximum of the corrections
only after this step. Their physical contributions are
bounded by $B_{3,m}+B_{4,m}$ once, and their restored
means by \eqref{eq:projcost} once. The bounds in
\eqref{eq:subset} imply
\[
  \sum_{m\le H}(B_{4,m}-C N\rho^2 h_m)_+\ll NH X^{-\eta},
  \qquad h_m=\begin{cases}
           \frS(m)&F=\Lamb,\\
           \ell/L&F=a,
         \end{cases}
\]
by taking $\cM$ to be the set where the expression inside
the positive part is positive, with $C$ sufficiently large.
For the third correction use \eqref{eq:one3}. Since
$\ell/L\le\rho$ and $\rho\ll1$, this gives
\eqref{eq:excess}. For the average use \eqref{eq:mean3},
\eqref{eq:subset} on all lines and
$\sum_{m\le H}\frS(m)\ll H$ from \eqref{eq:series}.
Together with \eqref{eq:projcost} this gives
\eqref{eq:lineav}, using any one fixed sufficiently large
accuracy. If $H^3/N\ge\exp(C_A\Xi)$ with $C_A$
sufficiently large, the third correction is empty since
$Y_*^3/X=o(1)$ and the fourth is omitted by
Section~\ref{sec:per}. The grid argument alone gives
\eqref{eq:linelog}.

For $H>N^{0.4}$ use \cite[Theorem 1.1]{Lines}, since
$427/1115<0.4$. If $H<N^{0.32}$ or $\rho$ is bounded below
by the chosen small constant, the prime upper bound of
Section~\ref{sec:three} and the trivial bound for signs
suffice for \eqref{eq:excess} and \eqref{eq:lineav}.
Indeed the log weighted higher powers on any single line
cost $O(N^{2/3}L^2)$ for large $N$. Squares satisfy
$(k-n)(k+n)=m^2$, giving $N^{o(1)}$ solutions, and higher
exponents give $O(N^{2/3}L)$ possible values. This error
is absorbed since $\frS(m)\gg1/L$. These cases do not
occur in \eqref{eq:linelog} for large $N$ except in the
range already covered by \cite{Lines}. This proves
Theorem~\ref{th:lines}.

\begin{proof}[Proof of Corollary~\ref{cor:common}]
Let $M=2^j$ with $j$ large and $M\le m<2M$. For each
dyadic $P$ from $2M$ to $2(2M)^4$ apply \eqref{eq:excess}
with $N=P$, $H=2M$ and $A=14$. Also take $P$ on a grid
of mesh $M j^{-6}$ from $M$ to $2M$, now with $H=P$.
Discard the lines $m\le H$ on which either error exceeds
the corresponding subtraction by more than $Pj^{-4}$,
for any of the weights. This discards $O(Mj^{-10})$
lines per test, hence $O(Mj^{-4})$ in total. The union
over $j$ has finite reciprocal sum. Include also the
finitely many heights below the first such block.

For any $m\le N\le m^4$, split the interval of interest
at dyadic endpoints above $2M$. The part in $[M,2M]$, if
present, can be tested at the first grid point $P\ge N$,
losing at most $O((1+Mj^{-6})L)$ at the lower end.
All the tests used have $P\asymp N$, $H\asymp m$ and
$m\le H$. Their parameters $\rho$ are $O(\rho_m)$, and
the extra errors are absorbed since $\frS(m)\gg1/L$ and
$\rho_m\ge1/L$. When $N>m^4$ the single-line bounds just
used in the proof of Theorem~\ref{th:lines} suffice, since
$\rho_m\ge1/8$.
\end{proof}

\subsect{The second sector assertion of Theorem~\ref{th:sector}}
Suppose $V\ge X^{23/36+\delta}$. We first explain the
radial term. On a norm interval of length $Y$ the sum of
$\Lamb$ over ideals is $Y+O_A(Y L^{-A})$. To verify the
short interval input, split into pieces of length
$\asymp X^{0.61}$, allowing a last error of that length
times logarithms. Apply \cite[Theorem 3.1(i), (1.1)
and (1.4)]{MSTT} on each piece to the progression
$1\bmod4$, since $0.61>7/12$. The approximant
$\Lambda^\sharp$ there has mean $2$ on the progression
to arbitrary logarithmic accuracy. Indeed its normalizer
is $\prod_{p<R}(1-1/p)^{-1}$ with $R=\exp((\log x)^{1/10})$
at the left endpoint $x$. For the odd primes below $R$
use inclusion-exclusion up to $j\asymp_A\log L$ with
large constant, taking neighboring Bonferroni bounds.
All products are $X^{o(1)}$ so the integer rounding errors
are negligible. The reciprocal sum at order $j$ is
$\le(C\log L)^j/j!$, which absorbs the normalizer.
The prime two supplies the remaining factor two.
Each split prime gives two ideals. Prime powers and
inert primes contribute $O(\sqrt X L^3)$ in total.
This proves the assertion, including smooth transitions
by partial summation with increased accuracy.

Apply \eqref{eq:nonprincipal} with $q=1$. The preceding
radial estimate and the angular average recover the
main term $2V/\pi$ up to $O_A(VL^{-A})$ after smoothing.
If $R_4=0$ this suffices. Otherwise we must
bound $R_4$ physically and after angular averaging. Fix
the small factors with product $\Delta$ in
\eqref{eq:fourcorr} and choose two of the large prime
ideals, of product $(v)$. Each point allows boundedly
many factorizations of the remaining pair. Apply the
Selberg square of Section~\ref{sec:three} to the quotient
by $\Delta(v)$, which must avoid split primes of norm
$\le z_*$. In the plane the split event at $l$ has
probability $2/l-1/l^2$. Compared to the independent law
with probabilities $2/l$, the likelihood ratios on hits
are at most one, and on misses they are $1+O(l^{-2})$.
Thus the square has expectation $\ll 1/L$.

Here is the density calculation with its error. For a test
of divisibility of the quotient by $\mathfrak h$, apply
\eqref{eq:divtest} to the divisor $\Delta(v)\mathfrak h$
on a positive smooth majorant of the sector. The density is
\[
           \frac1{\N\Delta\,|v|^2}\,\frac1{\N\mathfrak h}.
\]
This gives precisely the stated independent probabilities
by inclusion-exclusion at each split prime, even if it
divides $\N\Delta$. In the expanded square the full
divisor norms are at most $D_*^5 X^{0.52+0.04}$ and the
multiplicities, including the choices of the small factors
and the pair, are divisor bounded. The weights may be
majorized before the expansion as in
Section~\ref{sec:four}. Group by the full ideal divisor,
retaining the signs of the sieve coefficients, and use
\eqref{eq:divtest} on each dyadic range. Since $K\le X^{13/36}$
after truncation, the aggregate error still saves a fixed
power of $X$. The main term for fixed factors and pair
costs $O(V/(L\N\Delta\,|v|^2))$. Use \eqref{eq:freecost} twice.
The coefficient of \eqref{eq:fourcorr} is
$O(L\prod_j M(e_j))$ before the sieve. The version
of Lemma~\ref{lem:diff} without
$S_\Delta$ gives a total of $O(V\rho^2)$. The same
calculation on the full annulus with weight $O(|I|)$
bounds the angular mean.

Finally, if $d/L$ exceeds the small constant used in
\eqref{eq:endrange}, the required upper bound $O(V)$
follows directly by the same Selberg square without a
chosen pair. The divisor norms are at most $X^{0.04}$,
so even \eqref{eq:lattice} suffices on expansion.
Higher powers again cost $O(\sqrt X L^3)$. This completes
the proof of Theorem~\ref{th:sector}.

\Needspace{8\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, bibliography, programming
and internal reviews. No part is claimed to have been
verified and understood by a human. Selected algebraic
identities and inequalities were checked in Lean 4.
Separate finite tests in Python included congruences and
local densities. These checks do not certify the analytic
estimates or the theorems.

\end{document}